\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[a4paper,hmargin=28mm,top=26mm,bottom=28mm,footskip=12mm]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Arithmetic Quantum Unique Ergodicity and Effective Quantitative Rates on Noncompact Quotients of SLn(R)},
  pdfauthor={Peiwei Wu and Qian Peng},
  pdfsubject={Arithmetic quantum unique ergodicity, non-escape of mass, and higher-rank measure rigidity}
}

\newcommand{\qbinom}[3]{\genfrac{[}{]}{0pt}{}{#1}{#2}_{#3}}
\newcommand{\htfn}{\operatorname{ht}}
\newcommand{\covol}{\operatorname{covol}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\Mat}{\operatorname{Mat}}
\newcommand{\dist}{\operatorname{dist}}

\newtheorem{theorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}

\theoremstyle{remark}
\newtheorem*{remark}{Remark}

\title{Arithmetic Quantum Unique Ergodicity and Effective Quantitative Rates on Noncompact Quotients of $\mathrm{SL}_n(\mathbb{R})$}
\author{Peiwei Wu \and Qian Peng\thanks{Corresponding author: \href{mailto:qianpeng@student.unimelb.edu.au}{\texttt{\strut qianpeng@student.unimelb.edu.au}}}}
\date{2027-01-03}

\begin{document}
\maketitle

\begin{abstract}
Already in real rank two, measure classification on a noncompact arithmetic quotient neither excludes escape of mass nor gives a rate of equidistribution.
On \(X = \Gamma \backslash \mathrm{SL}_n(\mathbb{R})\) with \(\Gamma = \mathrm{SL}_n(\mathbb{Z})\) or \(\Gamma(N)\) at fixed level we consider all \(n \ge 3\), including \(n = 3\).
Apart from a fixed finite set of primes, we impose the determinant-one spherical Hecke equations at every prime \(p \equiv 1 \pmod M\), where \(M \ge 3\) is a fixed multiple of the level.
We prove tightness by the uniform bound \(\int_{\htfn > H} |f|^2 \, dm_X \ll_{n,M} H^{-\eta_n}\) for all \(L^2\)-normalized cuspidal vectors in this class, without archimedean spectral, regularity or \(K\)-type assumptions. In degree three, \(\eta_3 = 1/12\).
A signed identity accounts for the cross terms lost on projecting to integral characters.
If the full connected Cartan \(A\) preserves a \mbox{weak-\(*\)} limit of these measures on \(X\) or \(X/Z_K(A)\), the limit is Haar probability \(m_X\), with maximal entropy \(h_\mu(R_{a_x}) = \sum_{i<j}|x_i - x_j|\) in every direction \(x\), singular or regular.
For individual \(K\)-spherical Hecke--Maass cusp forms whose normalized real characteristic roots satisfy the logarithmically shrinking gap condition of Theorem~3, we give a computable modulus \(R_{n,M}(T) \to 0\) controlling discrepancy for bounded \(C^1\) tests with bounded first derivatives, up to a uniform multiplier. We prove no logarithmic or power rate for \(R_{n,M}(T)\).
\end{abstract}

\section{Mass in the cusp and Cartan invariance}\label{sec:statements}

In degree three a sublattice of prime index either contains a given shortest row or meets its line only in multiples of the prime. Restoring covolume one shortens the primitive row on this line in the first case and lengthens it in the second. Thus even deep in a cusp the elementary Hecke equation is not a recurrence in one direction. Shem-Tov's one-place entropy theorem allows loss of mass in the split case. To rule out escape we keep track of the short sublattice, not just its covolume.

Let \(n \ge 3\), \(G = \mathrm{SL}_n(\mathbb{R})\), \(K = \mathrm{SO}(n)\), and \(X = \Gamma \backslash G\), where \(\Gamma = \mathrm{SL}_n(\mathbb{Z})\) or the principal congruence subgroup \(\Gamma(N)\). Write \(m_X\) for Haar probability on the quotient. For \(x = (x_1,\ldots,x_n) \in \mathbb{R}^n\) with \(\sum_{i=1}^n x_i = 0\), set \(a_x = \diag(e^{x_1},\ldots,e^{x_n})\) and let
\[
  A = \left\{\exp(\diag x) : \sum_{i=1}^n x_i = 0\right\}
\]
denote the identity component of the full diagonal Cartan subgroup, acting on \(X\) by right translation \(R_{a_x}\). To each \(g \in G\) we associate the unimodular row lattice \(\Lambda_g = \mathbb{Z}^n g \subset \mathbb{R}^n\), its Euclidean successive minima \(\ell_1(\Lambda_g) \le \dots \le \ell_n(\Lambda_g)\), and the height function
\[
  \htfn(g) = \max\bigl(1,\ell_1(\Lambda_g)^{-1}\bigr).
\]
Rigidity requires invariance under \(A\), not under the other diagonal components. The cusp estimate requires neither.

Throughout we impose the full unramified determinant-one spherical Hecke equations at primes \(p \equiv 1 \pmod M\) for a fixed multiple \(M \ge 3\) of the level. One may take \(M = 3\) at full level and, at principal level \(N\), take \(M = 3N\). The finite set \(E\) of omitted primes is fixed for the entire family. Constants and prime thresholds, including those in Section~\ref{sec:consequences}, may depend on \(E\) even when this is not indicated. We assert no uniformity as the omitted set varies. For intermediate congruence subgroups \(\Gamma'\) with the corresponding Hecke equations, the tail and rigidity results follow by isometric pullback to \(\Gamma(M) \backslash G\).

\begin{theorem}[Uniform cusp estimate]\label{thm:cusp}
For \(n \ge 3\), define
\begin{equation}\label{eq:eta-def}
  b_k = \frac{k(n-k)}{n}, \qquad
  h_k = \frac{n}{\gcd(n,k)}\binom{n}{k}, \qquad
  H_* = \max_{1 \le k < n} h_k, \qquad
  \eta_n = \frac{1}{2 b_1 H_*}.
\end{equation}
For every unit vector \(f \in L^2_{\mathrm{cusp}}(X)\) satisfying the determinant-one spherical Hecke equations at all primes \(p \equiv 1 \pmod M\) outside a fixed finite exceptional set,
\begin{equation}\label{eq:cusp-tail}
  \int_{\htfn > H} |f|^2 \, dm_X \ll_{n,M} H^{-\eta_n} \qquad (H \ge 1),
\end{equation}
where the implied constant may also depend on the fixed exceptional set of primes.
\end{theorem}

No archimedean eigenvalue, regularity or right \(K\)-type condition enters \eqref{eq:cusp-tail}. For \(n = 3\), \(b_1 = 2/3\) and \(h_1 = h_2 = 9\) give \(\eta_3 = 1/12\). When the elementary positive-determinant Hecke equations of Section~\ref{sec:correspondences} hold individually, no splitting into phases is needed. We may then omit the factor \(n/\gcd(n,k)\) in \eqref{eq:eta-def}, giving \(\eta_3 = 1/4\). On the logarithmic height scale of each cut, Section~\ref{sec:prime-sum} gives every decay slope below \(3/(4H_*)\), rather than just \(1/(2H_*)\). This does not permit replacing \(H_*\) by \(h_k\) or improving every exponent in the original heights.

\begin{theorem}[Full-Cartan limits and maximal entropy]\label{thm:rigidity}
Let \(\mu\) be any weak-\(*\) limit point, in the one-point compactification of \(X\), of the probability measures \(|f|^2 m_X\) associated to unit vectors \(f \in L^2_{\mathrm{cusp}}(X)\) satisfying the Hecke equations of Theorem~\ref{thm:cusp}. Then \(\mu(X) = 1\). Moreover, if \(\mu\) is \(A\)-invariant on \(X\), then \(\mu = m_X\), and consequently for every \(x \in \mathbb{R}^n\) with \(\sum_{i=1}^n x_i = 0\) (including singular directions),
\begin{equation}\label{eq:entropy-id}
  h_\mu(R_{a_x}) = h_{m_X}(R_{a_x})
  = \sup_{\nu:\,(R_{a_x})_*\nu = \nu} h_\nu(R_{a_x})
  = D(x) = \sum_{1 \le i < j \le n} |x_i - x_j|,
\end{equation}
where the supremum ranges over all \((R_{a_x})\)-invariant Borel probability measures on \(X\).
\end{theorem}

Measured in units of \(D(x)\), the gain in \eqref{eq:entropy-id} is \(1/2\) over \(D(x)/2\) for \(x \ne 0\); at \(x = 0\) both entropies vanish. The conclusion descends to \(X / Z_K(A)\). Theorem~\ref{thm:rigidity} thus applies to invariant limits on the full-Cartan energy layer under the same cuspidality and level hypotheses. It gives neither invariance for arbitrary frame vectors nor a rate.

For a spherical form the measure we want to study is on the base, whereas the diagonal group acts on the frame bundle. We need a lift that changes the integrals of tests from the base by little and for which we can estimate the defect of invariance before taking a limit. Right differentiation preserves the Hecke equations, so the cusp estimate applies to the normalized lift whatever the order of differentiation. We can thus let this order grow with the eigenvalue. The resulting angular concentration compensates for the cost of recovering the individual Cartan directions as two characteristic roots approach one another.

\begin{theorem}[Individual spherical forms and algorithmic rate]\label{thm:spherical}
Let \(f \in L^2_{\mathrm{cusp}}(X)\) be a right \(K\)-invariant joint Hecke--Maass cusp form, \(L^2\)-normalized, with positive Laplace eigenvalue \(T^2\) in the trace normalization of Section~\ref{sec:lift}. In the regular-direction regime, assume that the normalized real characteristic roots defined in Section~\ref{sec:lift} have minimum separation at least \(\kappa > 0\) for all sufficiently large \(T\) (which includes all sequences whose normalized infinitesimal-character limit points are regular). More generally, set \(J = \lfloor \log_2 T \rfloor\) and assume that for \(J \ge 2\) all normalized characteristic roots are real with minimum separation at least \(\kappa J^{-1/(16(n-1))}\). Then for every bounded \(C^1\) function \(\psi\) on \(X\) with bounded first derivatives,
\begin{equation}\label{eq:quant-que}
  \left|\int_X \psi\bigl(|f|^2 - 1\bigr)\, dm_X\right|
  \le C_{n,M,\kappa} \|\psi\|_{C^1}\, R_{n,M}(T).
\end{equation}
The same inequality holds on \(X/K\), with \(R_n = R_{n,3}\) at full level.
\end{theorem}

Sections~\ref{sec:lift} and~\ref{sec:tarski} define \(R_{n,M}(T)\) by finite real-algebraic optimization and rational rounding at \(J = \lfloor \log_2 T \rfloor\). The modulus \(R_{n,M}(T)\) is nonincreasing and \(R_{n,M}(T) \to 0\) as \(T \to \infty\). Its only inputs are \((n,M,J)\) and the fixed omitted set \(E\). The computation may be prohibitive. It gives neither the multiplier in \eqref{eq:quant-que} nor a logarithmic or power order of decay. The modulus also applies to the normalized lifts of Section~\ref{sec:lift} and to frame vectors with a quantitative defect bound. Limiting \(A\)-invariance alone supplies none.

\subsection*{The argument and earlier work}

At a marked sublattice a signed identity for the loss under projection lets us treat both parabolic blocks together and remove a Sobolev bound. On the quotient a count of Hecke returns gives positive entropy on almost every component and excludes the proper equal-block orbits left by measure classification \cite[Theorem~1.3, p.~515; \S6]{EKL}.

The return bounds make sense for arbitrary measures. Comparing two of equal mass allows their limiting Haar contributions to cancel. We also use the fixed-progression prime number theorem, the unitary spherical parameter bound recalled in \cite{SV1} and real quantifier elimination \cite{Tarski}.

On arithmetic surfaces see \cite{Lin,Sound} and, for logarithmic savings on the modular surface, \cite{Huang,Zenz}. Neither the equivariant lift in \cite{SV1} nor the prime-degree division-algebra result in \cite{SV2} settles escape in the split case, where \cite{ST} allows loss of mass. For products of hyperbolic two- and three-spaces see \cite{STS22}. In hyperbolic four-space \cite{STS24} gives homogeneous alternatives, \cite{dFS24} proves tightness for a specific lattice, and \cite{dFS26} treats Pitale lifts. Spectral averages at growing volume \cite{BM,BMMP} and Eisenstein series \cite{Zhang,CDK,JK} involve different limits or normalizations.

Sections~\ref{sec:correspondences}\,--\,\ref{sec:prime-sum} share the signed parabolic method of \cite[\S\S1--6, 8]{PW27noncompact} (degree \(d\ge4\), with energy conditions for equidistribution). The angular localization in Section~\ref{sec:lift} is related to the compact calculation in \cite[\S1]{WP27compact}. We claim no priority for shared ingredients and use no preprint result as a premise.

\section{Correspondences with level and phases}\label{sec:correspondences}

On the principal cover we can use the elementary correspondences. At a given prime the elementary characters occurring in a determinant-one eigenvector differ only by a phase.

Put \(\Gamma_0 = \Gamma(M)\) (\(M \ge 3\)), \(X_0 = \Gamma_0 \backslash G\). Haar probability makes pullback from \(X\) to \(X_0\) isometric. For \(r \in \mathrm{GL}_n(\mathbb{R})\) with \(\det r > 0\) write \([r] = (\det r)^{-1/n} r \in G\). At an available prime \(p \equiv 1 \pmod M\) take \(r \in \mathrm{GL}_n(\mathbb{Z}[1/p])\) of determinant a power of \(p\) with \(r \equiv I \pmod M\) in \(\mathbb{Z}[1/p]\), where \(p\) is invertible modulo \(M\). For prescribed decreasing elementary exponents at \(p\) the Hecke operator sums evaluations at \([r]g\) over left \(\Gamma_0\)-cosets. Translating all exponents by the same integer scales \(r\) by a power of \(p\) without changing \([r]\).

These \(\Gamma_0\)-classes correspond bijectively to local row lattices \(\mathbb{Z}_p^n r \subset \mathbb{Q}_p^n\) of the prescribed type. After clearing denominators by a power of \(p\) we recover \(\mathbb{Z}^n r\) from its \(p\)-adic completion by taking the preimage modulo a sufficiently high power of \(p\). Since \(p \equiv 1 \pmod M\), every positive basis of \(\mathbb{Z}^n r\) has determinant congruent to \(1 \pmod M\). A left integral determinant-one change of basis makes it congruent to \(I \pmod M\), uniquely up to \(\Gamma_0\). Indeed \(\mathrm{SL}_n(\mathbb{Z}) \to \mathrm{SL}_n(\mathbb{Z}/M\mathbb{Z})\) is onto by elementary elimination at prime powers and the Chinese remainder theorem (trivially in dimension one). Smith form over \(\mathbb{Z}_p\) and the same lifting give right transitivity of \(\Gamma_0\) at each type: the diagonal stabilizer absorbs determinant units. For \(\Gamma \supset \Gamma_0\) we get the same list on pullbacks, with bases congruent to \(I \pmod M\) forming one \(\Gamma_0\)-class per lattice. This includes determinant-one operators at the original level.

Products of correspondences count lattice chains. At distinct primes the choices are independent. At one prime \(p\), after clearing scalar denominators, take the quotient of the outer lattice by the inner one. Passing to annihilators in its dual interchanges the two subquotient types. Since a finite abelian group is isomorphic to its dual, the counts agree. Inversion gives the adjoint since both covering maps preserve local Haar volume. Thus the operators commute, are normal on \(L^2(X_0)\) and have norm at most their degree before normalization. The elementary operators are
\begin{equation}\label{eq:elem-hecke}
  T_s = p^{-s(n-s)/2} \sum_{\Lambda / \Lambda' \simeq \mathbb{F}_p^s} [\Lambda']
  \qquad (0 \le s \le n),
  \qquad T_0 = T_n = 1, \qquad T_s^* = T_{n-s},
\end{equation}
where \([\Lambda']\) denotes evaluation at the marked basis of the sublattice \(\Lambda' \subset \Lambda = \mathbb{Z}^n\). By counting ordered bases, the number of \(j\)-dimensional subspaces of \(\mathbb{F}_p^a\) is the Gaussian binomial coefficient
\[
  G_p(a,j) = \qbinom{a}{j}{p} = \prod_{v=0}^{j-1} \frac{p^{a-v}-1}{p^{j-v}-1}
  \asymp_n p^{j(a-j)} \qquad (0 \le j \le a \le n),
\]
with the convention \(G_p(a,j) = 0\) whenever \(j < 0\) or \(j > a\).

Suppose \(v \in L^2(X_0)\) satisfies only the determinant-one equations at \(p\). Every monomial in \(T_1,\ldots,T_{n-1}\) of total index \(0 \pmod n\) acts by a scalar on \(v\). This applies in particular to \(T_s^n\) and \(T_s^* T_s = T_{n-s} T_s\): scaling by a power of \(p\) makes each endpoint determinant one. By commutativity the same equations hold on the cyclic space generated by \(v\) under \(T_1,\ldots,T_{n-1}\). This space is finite-dimensional since each \(T_s^n\) is scalar. Joint diagonalization of the commuting normal operators \(T_s\) splits \(v\) into orthogonal eigenvectors.
Since \(T_s^* T_s\) acts by a single scalar on \(v\), all the systems have the same moduli in coordinates \(\lambda_s\), hence the same zero indices. For any two systems the ratios of the nonzero coordinates respect every relation in \(\mathbb{Z}/n\mathbb{Z}\) among their indices, using the adjoints \(T_s^* = T_{n-s}\) for negative coefficients. These ratios define a character of a subgroup of \(\mathbb{Z}/n\mathbb{Z}\), which extends to the whole cyclic group. Thus at most \(n\) systems occur, related by
\[
  \lambda_s \longmapsto \zeta^s \lambda_s \qquad (\zeta^n = 1).
\]
For any one occurring system, define the Hecke polynomial and maximal Satake modulus
\[
  \Lambda(z) = \sum_{s=0}^n \lambda_s z^s = \prod_{i=1}^n (1 + \alpha_i z),
  \qquad R = \max_{1 \le i \le n} |\alpha_i|.
\]
Since \(\lambda_0 = \lambda_n = 1\) and \(\lambda_{n-s} = \overline{\lambda_s}\) by adjunction, we have \(\prod_{i=1}^n \alpha_i = 1\) and the multiset \(\{\alpha_i\}\) is closed under \(\alpha \mapsto \overline{\alpha}^{-1}\). Hence
\[
  1 \le R = \max_{1 \le i \le n} |\alpha_i^{-1}| \le p^{O_n(1)}
\]
by \eqref{eq:elem-hecke} and standard root bounds for monic polynomials. The phase rotations leave \(R\) unchanged. We need no estimate towards Ramanujan.

\section{Marked gaps and their boundary}\label{sec:marked-gaps}

The shortest row detects escape, but the first large jump in the successive minima may occur at any rank. For a cut \(1 \le k < n\) put \(m = n - k\). We mark a primitive rank-\(k\) sublattice \(B \subset \Lambda_g\) (the bottom block) and let \(C\) be the orthogonal projection of \(\Lambda_g\) onto \(B^\perp\). Integration on the marked cover means summing over all primitive rank-\(k\) marks above each point and integrating against \(m_X\). Define the gap ratio and the logarithmic parabolic height by
\begin{equation}\label{eq:Dk-x}
  D_k = \frac{\ell_1(C)}{\ell_k(B)}, \qquad
  x = \log \frac{\covol(C)^{1/m}}{\covol(B)^{1/k}}
    = -\frac{\log \covol(B)}{b_k},
\end{equation}
where the second equality uses \(\covol(B)\covol(C) = \covol(\Lambda_g) = 1\) and \(b_k = k(n-k)/n\). Whenever \(D_k > 1\), the mark \(B\) is unique of its rank, being the saturation of the \(k\) shortest linearly independent rows of \(\Lambda_g\). Write \(E_v\) for the pullback of a function \(v\) to the marked cover.

Integral basis completion and finite index of \(\Gamma_0\) in \(\mathrm{SL}_n(\mathbb{Z})\) show that there are only finitely many \(\Gamma_0\)-orbits of primitive rank-\(k\) marks. On each marking component, introduce block upper-triangular coordinates
\[
  g = n(u)\diag(a,b)k_\infty, \qquad
  n(u) = \begin{pmatrix} I_m & u \\ 0 & I_k \end{pmatrix},
\]
where \(b\) and \(a\) are row bases of \(B\) and \(C\), respectively, and \(k_\infty \in K\). In an adapted basis the stabilizer in \(\Gamma_0\) has principal congruence special linear diagonal blocks and radical \(M\mathbb{Z}^{m \times k}\). Since \(M \ge 3\), negative block determinants are excluded; the remaining orthogonal redundancy is compact. Radical invariance makes \(u\) uniform on \(\mathbb{R}^{m\times k} / M\mathbb{Z}^{m\times k}\). The remaining density is proportional to \(((\det a)^k / (\det b)^m)^{-1}\) times Levi Haar and rotation measures, by the conjugation Jacobian of \(n(u)\). Elementary Hecke representatives can be taken block upper triangular and congruent to \(I \pmod M\): choose bases in the projection and bottom intersection, then adjust upper lifts by bottom rows. This preserves the reference mark, and integral changes of reference basis preserve the level.

We record the elementary lattice-reduction inequalities used repeatedly below. Starting from a lattice \(\Lambda\), successively project orthogonal to a shortest primitive row. Lifting a shortest projected vector with coefficient at most \(1/2\) along the removed row gives a vector whose projected length is at least \((\sqrt{3}/2)\) times the removed row length. Induction and size reduction yield a basis with orthogonalized lengths \(d_1,\ldots,d_n\) satisfying \(d_{i+1} \ge (\sqrt{3}/2)d_i\) and earlier orthogonal coefficients bounded by \(1/2\) in the corresponding lengths. Its first \(i\) rows have lengths \(O_n(d_i)\), whereas any \(i\) linearly independent rows include one projecting nontrivially after \(i-1\) steps and hence having length at least \(d_i\). Therefore \(d_i \asymp_n \ell_i\), \(\covol(\Lambda) \asymp_n \prod_{i=1}^n \ell_i\), and the reduced basis matrix and its inverse have operator norms \(O_n(\ell_n)\) and \(O_n(\ell_1^{-1})\). Any projected vector of \(C\) lifts to \(\Lambda_g\) with parallel component \(O_n(\ell_k(B))\). In particular, a large adjacent successive-minimum ratio \(\ell_{k+1}/\ell_k\) produces a short mark with \(D_k \gg_n \ell_{k+1}/\ell_k\), and whenever \(D_k > 1\) the first \(k\) successive minima of \(\Lambda_g\) coincide with those of \(B\) and \(\ell_{k+1}/\ell_k \asymp_n D_k\).

Cuspidality gives an initial estimate at the cost of a derivative. Fix a Sobolev bound \(L \ge 1\) and a determinant-one Hecke character. Consider all smooth vectors \(v \in L^2_{\mathrm{cusp}}(X_0)\) in this eigenspace with \(\|v\|_2 \le 1\) and \(\|\nabla v\|_2 \le L\), where \(\nabla\) denotes right differentiation in a Frobenius orthonormal basis of \(\mathfrak{sl}_n(\mathbb{R})\). For the sharper exponent we fix the elementary character throughout the supremum below, avoiding phase splitting. Each orthogonal component of Section~\ref{sec:correspondences} stays in the class: the spectral projections commute with right translation and hence with differentiation. Rational correspondences preserve cuspidality by passage to a common finite-index unipotent period before integration over each conjugated radical. No eigenspace multiplicity enters.

\begin{lemma}[Torus Poincar\'e bound and gap-boundary control]\label{lem:torus-boundary}
For every vector \(v\) in the class above and every \(U \ge 1\),
\begin{equation}\label{eq:torus-poincare}
  \|\mathbf{1}_{D_k > U} E_v\|^2 \ll_{n,M} L^2 U^{-2}.
\end{equation}
Define \(S(t)\) (\(t \ge 0\)) to be the supremum over all cuts \(1 \le k < n\) and all vectors \(v\) in the class of the squared mass \(\|\mathbf{1}_{\{D_k > 1,\, x \ge t\}} E_v\|^2\). Then \(S(t) \le 1\) and \(S(t) \ll_{n,M} L^2 e^{-t/n}\). Moreover, setting \(c_0 = 1/(2n)\) and \(c_1 = 1/(4n^2)\), for all sufficiently large \(u\) depending only on \(n\),
\begin{equation}\label{eq:gap-boundary}
  \|\mathbf{1}_{\{1 < D_k \le e^{c_0 u},\, x \ge u\}} E_v\|^2 \le n\, S\bigl((1+c_1)u\bigr).
\end{equation}
\end{lemma}

\begin{proof}
On \(D_k > U \ge 1\) a derivative along the radical torus \(u\) is right differentiation by \(a^{-1}(du)b\) up to orthogonal conjugacy. In reduced bases of \(B\) and \(C\) the norm of \(a^{-1}(du)b\) for a unit direction is \(O_{n,M}(\ell_k(B)/\ell_1(C)) = O_{n,M}(U^{-1})\); a finite set of residue representatives suffices to adjust bases at principal level, at cost depending only on \((n,M)\). The whole torus lies in \(D_k > U\) and \(E_v\) has mean zero there by cuspidality. Torus Poincar\'e and uniqueness for \(D_k > 1\) give \eqref{eq:torus-poincare} and \(S(t) \le 1\).

To bound \(S(t)\) and the small-gap region, introduce
\[
  u_i = -\log(\ell_1\cdots \ell_i), \qquad u_0 = 0, \qquad u_n = O_n(1), \qquad
  U_* = \max_{0 < i < n} \frac{u_i}{b_i}, \qquad b_0 = b_n = 0.
\]
On the event \(D_k > 1\), we have \(u_k = b_k x + O_n(1)\) and
\[
  2u_k - u_{k-1} - u_{k+1} = \log(\ell_{k+1}/\ell_k) = \log D_k + O_n(1).
\]
By \(2b_i - b_{i-1} - b_{i+1} = 2/n\) for \(1 \le i < n\), any index \(i\) attaining \(U_* = u_i/b_i\) satisfies \(\log(\ell_{i+1}/\ell_i) \ge (2/n) U_* - O_n(1)\). Applying \eqref{eq:torus-poincare} and summing over the \(n-1\) possible indices gives \(S(t) \ll_{n,M} L^2 e^{-t/n}\). The dependence on \(L\) disappears in Sections~\ref{sec:localization}\,--\,\ref{sec:prime-sum}.

Finally, on the event \(\{1 < D_k \le e^{c_0 u},\, x \ge u\}\), we have \(u_k \ge b_k u - O_n(1)\). If \(U_* \le (1+2c_1)u\), then
\[
  \log D_k = 2u_k - u_{k-1} - u_{k+1} + O_n(1)
  \ge \Bigl(\frac{2}{n} - 2c_1(b_{k-1} + b_{k+1})\Bigr) u - O_n(1).
\]
Since \(b_i \le n/4\) and \(c_1 = 1/(4n^2)\), the coefficient of \(u\) is at least \(7/(4n) > 1/(2n) = c_0\), contradicting \(D_k \le e^{c_0 u}\) for sufficiently large \(u\). Hence \(U_* > (1+2c_1)u\), and the maximizing index \(i\) supplies a unique mark with \(D_i > 1\) and \(x_i \ge U_* - O_n(1) \ge (1+c_1)u\). Summing over the at most \(n-1 < n\) possible maximizing indices proves \eqref{eq:gap-boundary}. The transfer to a larger height at another cut is uniform even when the Levi shapes of \(B\) and \(C\) are arbitrarily distorted.
\end{proof}

\section{\texorpdfstring{T\kern.08em wo}{Two} families of shifts}\label{sec:shifts}

Sublattices in the two blocks move height in opposite directions. We separate these moves before projecting to integral radical characters.

Fix a marking component and an available prime \(p \equiv 1 \pmod M\). In the block upper-triangular parabolic over \(\mathbb{Q}_p\) restrict both block determinants to \(p^{\mathbb{Z}}\). Let \(J_0\) be the compact open subgroup with integral determinant-one Levi factors and integral radical. For each compact open subgroup \(J \subset J_0\) take the marked real quotient with the additional \(p\)-adic condition \(J\) on its arithmetic stabilizer and multiply the measure by \(\vol(J)\), with \(\vol(J_0) = 1\). The original stabilizer is dense in \(J_0\) by elementary residue lifting and arbitrary radical digits. Thus the index of each refinement is precisely compensated by the volume factor, and the pullbacks are isometric. Write \(\mathcal{H}_p\) for the Hilbert completion of the directed union, with intersections giving common refinements.

Any rational block upper-triangular matrix \(r\), integral and invertible at all primes other than \(p\), congruent to \(I \pmod M\), with diagonal blocks \(R_0 \in \mathrm{GL}_m(\mathbb{Q}_p)\) and \(S_0 \in \mathrm{GL}_k(\mathbb{Q}_p)\) of determinants \(p^i\) and \(p^j\), acts on \(\mathcal{H}_p\) by
\begin{equation}\label{eq:unitary-Vr}
  V_r v(g) = p^{-(ik - jm)/2} v([r]g), \qquad V_r V_s = V_{sr}.
\end{equation}
This action is unitary on \(\mathcal{H}_p\). Indeed, shrinking \(J\) so that \(r^{-1} J r \subset J_0\) conjugates the corresponding arithmetic groups while leaving conditions outside \(p\) unchanged. Bare evaluation maps one fundamental domain onto another of equal real Haar volume, whereas \(r^{-1} n(u) r = n(R_0^{-1}u S_0)\). On the radical Lie algebra \(\mathfrak u\) the Jacobian is
\[
  |\det(\operatorname{Ad}_{r^{-1}}|_{\mathfrak u})|_p
  = |\det R_0|_p^{-k}|\det S_0|_p^m = p^{ik-jm}.
\]
Levi conjugation preserves volume. Thus the ratio \(\vol(r^{-1}Jr)/\vol(J)\) cancels the squared weight in \eqref{eq:unitary-Vr}. Elementary shears over \(M\mathbb{Z}[1/p]\) and diagonal powers of \(p\) give density of rational moves. Finite-stage vectors have open stabilizers, so the action extends continuously. Averaging over finite refinements identifies the \(J_0\)-invariants with the original marked space. Scalar powers of \(p\) act trivially.

The characters of the radical \(\mathbb{Q}_p^{m \times k}\) are \(u \mapsto \chi(\tr(Fu))\), where \(F \in \mathbb{Q}_p^{k \times m}\) and \(\chi\) has conductor \(\mathbb{Z}_p\). On \(p^{-h}\mathbb Z_p^{m\times k}\) vectors fixed by \(p^h\mathbb Z_p^{m\times k}\) admit finite Fourier expansion. Their union is dense, and increasing \(h\) refines the projections by restriction. Projection \(\Pi\) onto integral radical invariants restricts the spectrum to \(F \in \Mat_{k\times m}(\mathbb{Z}_p)\). In the opposite action \(V_r V_s=V_{sr}\) we have \(V_{n(u)}V_r=V_r V_{n(R_0uS_0^{-1})}\), so the character transforms by \(F \mapsto S_0^{-1} F R_0\), not by the substitution in the volume calculation. Spectral support always refers to these projections, even for continuous spectrum.

Throughout, the Levi sums and their adjoints act on the fixed space of \(\mathrm{SL}_m(\mathbb Z_p)\times\mathrm{SL}_k(\mathbb Z_p)\); integral support means its intersection with \(\operatorname{ran}\Pi\). Define the uncompressed sums as follows:
\begin{itemize}
  \item \(A_i\) sums over upper elementary sublattices of index \(p^i\) with weight \(p^{-i(m-i)/2}\) (\(0 \le i \le m\));
  \item \(C_j\) sums over bottom elementary superlattices of relative index \(p^j\) with weight \(p^{-j(k-j)/2}\) (\(0 \le j \le k\)).
\end{itemize}
Before compression to integral characters, these operators and their adjoints all commute by the lattice-chain argument of Section~\ref{sec:correspondences} applied to each Levi factor together with multiplicativity of \eqref{eq:unitary-Vr} (equivalently, each coset sum is a compact Levi average of a single move times its degree). Inversion yields adjoints since forward and reverse degrees agree. By the character rule \(F \mapsto S_0^{-1} F R_0\), both forward lists \(A_i\) and \(C_j\) preserve integral spectral support \(F \in \Mat_{k\times m}(\mathbb{Z}_p)\). Restricting them to that integral support, set
\begin{equation}\label{eq:shift-defs}
  Z = A_m = C_k, \qquad L_p = Z^*, \qquad
  X_i = A_i^* = L_p A_{m-i}, \qquad Y_j = C_j^* = L_p C_{k-j},
\end{equation}
with index zero denoting the identity. Note that \(A_m\) and \(C_k\) agree because their central moves differ by a scalar power of \(p\). Before compression, \(Z\) is unitary and sends \(F \mapsto pF\); inversion multiplied by the central move maps each elementary list to its complementary index, so compressing at the output gives \eqref{eq:shift-defs}. All backward letters \(X_i, Y_j\) mutually commute by adjunction. On the original integral-character space,
\begin{equation}\label{eq:LpZ-Qpi}
  L_p Z = 1, \qquad Q_{p,i} = Z^i L_p^i = \mathbf{1}_{F \in p^i \Mat_{k\times m}(\mathbb{Z}_p)}.
\end{equation}
Geometrically, \(Q_{p,i}\) averages over the enlarged radical \(p^{-i}\Mat_{m\times k}(\mathbb{Z}_p)\), which on the real torus is the uniform average of translations \(n(Mu/p^i)\) over integral digits \(u \bmod p^i\). Consequently, the projections \(Q_{p,i}\) commute across distinct primes, commute with the coordinates \(x\) and \(D_k\), and commute with \(Z_q, L_q\) for every \(q \ne p\), since multiplication by \(q\) permutes digits modulo \(p^i\). No disjointness of distinct-prime Hecke orbits is assumed.

On a marked pullback, the elementary Hecke operator \eqref{eq:elem-hecke} decomposes as
\begin{equation}\label{eq:Ts-transport}
  T_s = \sum_{i+j=s} Y_j A_i.
\end{equation}
Indeed, for projected and bottom sublattices of elementary indices \(i\) and \(j\) respectively, the upper-right lifts modulo bottom rows are \(\mathbb{F}_p\)-linear maps from an \((m-i)\)-dimensional quotient to a \(j\)-dimensional subspace (as the sublattice must contain \(p\) times the ambient lattice). Extending each such map to the ambient upper space realizes every lift equally often via the integral radical average at the output, with no intermediate projection loss because \(A_i\) preserves integral support. There are \(p^{(m-i)j}\) lifts, and the net exponent of \(p\) per choice is
\[
  -\frac{i(m-i)}{2} - \frac{j(k-j)}{2} - \frac{ik - jm}{2} - (m-i)j
  = -\frac{s(n-s)}{2}.
\]
Elementary lattice inclusions show that each letter propagates by \(O_n(\log p)\) in both \(x\) and \(\log D_k\), with operator norm \(p^{O_n(1)}\). More precisely, a forward letter of index \(i\) in block size \(a \in \{m,k\}\) evaluates at \(x + (i/a)\log p\), whereas its backward adjoint evaluates at \(x - (i/a)\log p\); displacements of products add.

\begin{proposition}[Triangular elimination and annihilating polynomials]\label{prop:annihilators}
Suppose a pullback \(w\) satisfies the elementary Hecke equations with polynomial \(\Lambda(z) = \sum_{s=0}^n \lambda_s z^s = \prod_{i=1}^n(1+\alpha_i z)\). Set \(Y(z) = \sum_{j=0}^k Y_j z^j\) and define formal power series coefficients \(D_i(Y) = [z^i]\bigl(\Lambda(z)/Y(z)\bigr)\). Then
\begin{equation}\label{eq:triangular-elim}
  A_i w = D_i(Y) w \quad (0 \le i \le n), \qquad
  X_i w = L_p D_{m-i}(Y) w \quad (0 \le i \le m),
\end{equation}
with the convention \(A_i = 0\) for \(i > m\). Furthermore, \(Y_j\) and \(X_i\) are annihilated on \(w\) by the monic polynomials
\begin{equation}\label{eq:monic-XY}
  \prod_{|I|=k}\bigl(t - e_j(\alpha_I)\bigr) \quad \text{for } Y_j,
  \qquad
  \prod_{|I|=m}\bigl(t - e_i(\alpha_I^{-1})\bigr) \quad \text{for } X_i,
\end{equation}
where \(e_r\) is the \(r\)-th elementary symmetric polynomial. On an unsplit determinant-one eigenvector \(f\), the shift \(L_p = Y_k\) is annihilated by the monic polynomial of degree \(h_k = \frac{n}{\gcd(n,k)}\binom{n}{k}\)
\begin{equation}\label{eq:Lp-annihilator}
  \prod_{|I|=k}\left(t^{n/\gcd(n,k)} - \Bigl(\prod_{a \in I} \alpha_a\Bigr)^{n/\gcd(n,k)}\right),
\end{equation}
whose constant term has modulus \(1\), and whose coefficient of \(t^i\) satisfies, with \(l = \min(k,m)\),
\begin{equation}\label{eq:two-ended-bound}
  |c_i| \le 2^{h_k} R^{l \min(i, h_k - i)}.
\end{equation}
\end{proposition}

\begin{proof}
Compression makes the order of substitution important. Inserting \(A_{i-j} w = D_{i-j}(Y)w\) into \(\lambda_i w = A_i w + \sum_{j=1}^{\min(k,i)} Y_j A_{i-j} w\) from \eqref{eq:Ts-transport} gives the first identity in \eqref{eq:triangular-elim} without commuting a forward shift past a backward one. Applying \(L_p\) and using \(X_i = L_p A_{m-i}\) gives the second. In the commutative ring of backward operators modulo the annihilator of \(w\), the degree-\(m\) truncation \(D(z) = \sum_{i=0}^m D_i(Y) z^i\) satisfies \(D(z)Y(z) = \Lambda(z)\), \(D_m L_p = 1\) and \(X_i = L_p D_{m-i}\).

To prove \eqref{eq:monic-XY} without assuming the quotient ring is reduced (so coincident Satake parameters cause no obstruction), take two formal lists of independent indeterminates of lengths \(m\) and \(k\). Substituting the \(j\)-th elementary symmetric function of the length-\(k\) list into the product over all \(k\)-subsets of the combined list makes one factor vanish identically; expressing the identity in terms of the two separate sets of elementary symmetric functions and specializing yields the annihilator for \(Y_j\). Inverting the top coefficient \(D_m\) handles the reciprocal list and gives the annihilator for \(X_i\).

On an unsplit determinant-one eigenvector \(f\), the phases of Section~\ref{sec:correspondences} multiply \(\prod_{a \in I} \alpha_a\) by \(\zeta^k\), whose \((n/\gcd(n,k))\)-th power is \(1\). Hence \eqref{eq:Lp-annihilator} annihilates \(L_p\) on every orthogonal phase component simultaneously, and therefore on \(f\). (When individual elementary equations hold, ordinary first powers suffice.) Write \(q=n/\gcd(n,k)\) and \(\beta_I=\prod_{a\in I}\alpha_a\). Complementation and \(\prod_a\alpha_a=1\) give \(|\beta_I^{\pm1}|\le R^l\). Each root satisfies \(t^q=\beta_I^q\), hence \(|t^{\pm1}|=|\beta_I^{\pm1}|\le R^l\). The product of all root moduli is one, since each index occurs equally often. Bounding each coefficient from both ends gives \eqref{eq:two-ended-bound}.
\end{proof}

\begin{remark}[Local justification on marked pullbacks]
The marked norm may be infinite. On a relatively compact chart each finite word at fixed level uses only finitely many branches and compact averages. Insert a smooth compact cutoff equal to \(1\) on all intermediate and final images to check the identities. The Hecke equations are used on the original pullback, never on the cutoff vector.
\end{remark}

\section{Controlling the loss at integral characters}\label{sec:signed-boundary}

In the scalar model of Section~\ref{sec:obstructions} the annihilator \eqref{eq:Lp-annihilator} of \(L_p\) allows the Satake modulus \(R\) to be too large for decay. To control \(R\) we need both backward families. Compression need not preserve normality. Nevertheless, the difference between the squared norms of \(T_i'\) and \((T_i')^*\) on a vector can be estimated using only smaller indices, uniformly in the prime.

\begin{proposition}[Signed boundary inequality]\label{prop:signed-boundary}
For either backward family \(T_i' = X_i\) (\(a = m\)) or \(T_i' = Y_i\) (\(a = k\)), and every vector \(v\) supported on integral radical characters,
\begin{equation}\label{eq:signed-boundary}
  \|(T_i')^* v\|^2 \le \|T_i' v\|^2 + C_n \sum_{0 \le j < i} \|(T_j')^* v\|^2,
\end{equation}
where \(C_n\) depends only on \(n\) (and is independent of \(p\), \(M\), and the character rank).
\end{proposition}

\begin{proof}
On the compact-Levi fixed space we use bottom row lattices for the \(Y\)-family and inverse-transpose upper matrices with transposed character for the \(X\)-family. Before compression the backward sum and its adjoint have equal norms on every vector by normality. Projection to integral characters leaves the output of the adjoint unchanged. Thus \(\|(T_i')^* v\|^2 - \|T_i' v\|^2\) is exactly the squared norm discarded from the backward sum.

For a lattice \(E\) in the moving \(a\)-dimensional space \(\mathbb{Q}_p^a\), write \(v(E)\) for the unitary evaluation on a basis of determinant a pure power of \(p\) in this convention. By the spectral character rule, \(v(E)\) is supported on characters \(F\) satisfying
\[
  E \subseteq D_F = \{z \in \mathbb{Q}_p^a : zF \text{ is integral}\},
\]
with \(F\) transposed in the dual \(X\)-case. A common right move \(h\) sends \(E \mapsto Eh\) and \(F \mapsto h^{-1}F\). The complex spectral pairing of \(v(E)\) and \(v(E')\) is supported where \(E, E' \subseteq D_F\). We shall match its coefficient on the two sides before taking absolute values. On a complement of the kernel the integrality condition cuts out a lattice; the kernel itself is divisible by the prime. Hence \(D_F / p D_F\) has finite dimension over \(\mathbb{F}_p\). For any integral lattice \(B' \subseteq D_F\), define \(\rk(B')\) to be the \(\mathbb{F}_p\)-dimension of the image of \(B'\) in \(D_F / p D_F\).

At the standard central lattice \(B'\), the projection loss sums over ordered pairs of sublattices \(E, E'\) of \(B'\) with indicator \(\mathbf{1}_{B' \not\subseteq D_F}\). We compare this loss against the reverse quadratic forms
\begin{equation}\label{eq:reverse-form}
  \bigl\langle \phi(\rk B')(T_j')^* v,\, (T_j')^* v \bigr\rangle,
\end{equation}
which count pairs of enlargements \(E, E'\) of \(B' \subseteq D_F\). In either sum we can fix \(E\) at the standard lattice and sum over \(B'\) and \(E'\) instead. Indeed common moves are unitary and transport spectral projections. Each endpoint stabilizer is transitive on incident neighbors of the given type, with both incidence degrees equal to \(G_p(a,i)\) (or \(G_p(a,j)\) in \eqref{eq:reverse-form}). The exchange factor is therefore \(1\).

Now fix the two endpoints \(E, E'\) and set \(I = E \cap E'\), \(S = E + E'\). Equal covolume and elementary incidence imply \(pS \subset I\) and \([S:E] = [S:E'] = [E:I] = [E':I] = p^b\) for an integer \(0 \le b \le \lfloor a/2 \rfloor\), whence \(\dim_{\mathbb{F}_p}(I/pS) = a - 2b\). Put \(r = \rk(I)\). For the projection loss, the admissible central lattices satisfy \(S \subseteq B' \subseteq p^{-1} I\) with \([B':S] = p^{i-b}\). Multiplying by \(p\) identifies these choices with \((i-b)\)-dimensional subspaces of \(I/pS\), and the condition \(B' \subseteq D_F\) holds if and only if \(pB'\) lies in the kernel of \(I/pS \to D_F/pD_F\). Thus the exact loss coefficient for the pair \((E,E')\) is
\begin{equation}\label{eq:loss-coeff}
  p^{-i(a-i)}\bigl(G_p(a-2b,i-b) - G_p(a-2b-r,i-b)\bigr).
\end{equation}
The coefficient in \eqref{eq:loss-coeff} vanishes whenever \(b \ge i\), and the exact exponent identity \(i(a-i) - (i-b)(a-i-b) = b(a-b)\) shows that \eqref{eq:loss-coeff} is \(O_n(p^{-b(a-b)})\).

For the reverse form \eqref{eq:reverse-form}, the admissible central lattices satisfy \(pS \subseteq B' \subseteq I\) with codimension \(j - b\) in \(I\). By linear changes of basis, the distribution of \(z = \rk(B')\) depends only on \(d = a - 2b\), \(r\), and \(s = d - j + b\). Explicitly, the number of \(s\)-dimensional subspaces of a \(d\)-dimensional \(\mathbb{F}_p\)-vector space whose image under a linear map of rank \(r\) has dimension \(z\) is
\begin{equation}\label{eq:rank-count}
  G_p(r,z)\, G_p(d-r, s-z)\, p^{z(d-r-s+z)}
\end{equation}
for feasible dimensions, counted by choosing the \(z\)-dimensional image, the \((s-z)\)-dimensional intersection with the kernel, and the graph of a splitting. Consequently, the coefficient of \((E,E')\) in \eqref{eq:reverse-form} vanishes for \(b > j\), equals \(p^{-j(a-j)}\phi(r)\) when \(b = j\), and is bounded by \(C_n \|\phi\|_\infty p^{-b(a-b)}\) for \(b < j\).

The coefficients form a triangular system. We descend from \(j = \min(i-1, \lfloor a/2 \rfloor)\) to \(j = 0\), taking \(\phi_j(r)\) to be the residual coefficient of \eqref{eq:loss-coeff} at \(b = j\) multiplied by \(p^{j(a-j)}\), extended by \(0\) outside \(0 \le r \le a - 2j\). Subtracting \eqref{eq:reverse-form} cancels that coefficient, leaves \(b > j\) untouched and preserves the bounds at lower indices up to constants depending only on the block size. This gives signed multipliers \(\phi_j\) with \(\|\phi_j\|_\infty \ll_n 1\) and an exact identity of quadratic forms. The identity concerns the original complex pairings: an estimate of their absolute values would not justify this cancellation. Only now do we bound each reverse form by \(\|\phi_j\|_\infty \|(T_j')^* v\|^2\) to obtain \eqref{eq:signed-boundary}. This works for \(a \ge 1\), including \(a = 1, 2\), without any rank hypothesis on \(F\).
\end{proof}

\begin{remark}[Explicit degree-three verification]
When \(n = 3\), the two cuts are \((k,m) = (1,2)\) and \((k,m) = (2,1)\), for which \eqref{eq:Ts-transport} reads
\[
  T_1 = A_1 + L_p, \quad T_2 = Z + L_p A_1, \quad T_3 = L_p Z
  \qquad (k=1,\, m=2),
\]
and
\[
  T_1 = Z + Y_1, \quad T_2 = Y_1 Z + L_p, \quad T_3 = L_p Z
  \qquad (k=2,\, m=1).
\]
For the block of size \(a = 2\) at index \(i = 1\), only \(b = 0\) survives in \eqref{eq:loss-coeff}, and since the \(1 \times 2\) or \(2 \times 1\) character matrix has rank at most \(1\), the nonzero-rank coefficient equals \(p^{-1}((p+1) - 1) = 1\). For \(i = a\) in either block size, the difference in \eqref{eq:signed-boundary} is literally \(\|(1 - Z L_p)v\|^2\). Thus at \(n = 3\), inequality \eqref{eq:signed-boundary} holds with just the \(j = 0\) term and multiplier at most \(1\). The roots in \eqref{eq:monic-XY} for \(L_p\) are \(\{\alpha_1,\alpha_2,\alpha_3\}\) and \(\{\alpha_1^{-1},\alpha_2^{-1},\alpha_3^{-1}\}\), respectively, and the determinant-one annihilator \eqref{eq:Lp-annihilator} has degree \(h_1 = h_2 = 9\) at both cuts. Neither cut requires a fourth coordinate or a lower bound on any individual Fourier coefficient.
\end{remark}

\section{Localization and exclusion of large Satake parameters}\label{sec:localization}

The preliminary tail bound still depends on a derivative. We shall show that a suitably weighted tail cannot come close to its supremum far out in the cusp, however large that derivative may be. Put
\[
  \delta = \frac{3}{4 H_*}, \qquad
  \epsilon = \frac{1}{8 n H_*}, \qquad
  G(t) = S(t)\exp\bigl\{\delta t - (1+t)^{7/8}\bigr\}.
\]
Since \(\delta < 1/n\), Lemma~\ref{lem:torus-boundary} shows that \(\sup_{t \ge 0} G(t)\) is finite for each \(L \ge 1\) and each Hecke character. To make the bound independent of \(L\) and the character, suppose to the contrary that there are classes and positions \(t \to \infty\) at which \(G(t) > 0\) is at least half the corresponding supremum. Choose a cut \(k\) and a vector \(f\) in that class giving at least half of \(S(t)\). Neither supremum need be attained. We need a band wide enough to contain almost all the tilted mass but narrower than the displacement of a single nontrivial backward shift. Put
\[
  \sigma = \delta - \frac{7}{8}(1+t)^{-1/8}, \qquad
  P = \exp(t^{3/4}), \qquad
  w = \frac{t^{3/4}}{20 n}, \qquad
  J = [t - w,\, t + w].
\]
For sufficiently large \(t\) we have \(\delta/2 < \sigma < \delta\). Because the second derivative of \((1+u)^{7/8}\) is comparable to \(-u^{-9/8}\), the near-maximizer property gives, for all \(t/3 \le u \le 3t\),
\begin{equation}\label{eq:Su-decay}
  S(u) \le 2 S(t)\exp\bigl\{-\sigma(u - t) - c\, t^{-9/8}(u - t)^2\bigr\},
\end{equation}
with an absolute constant \(c > 0\). Define the finite-norm localized vectors
\[
  F(v) = \mathbf{1}_{\{D_k > 1,\, t/2 \le x \le 2t\}}\, e^{\sigma(x-t)/2} E_v / \sqrt{S(t)}.
\]
Summing \eqref{eq:Su-decay} over unit strips in \(u\) gives \(\|F(v)\| = O_n(\sqrt{t})\) and \(\|\mathbf{1}_{x \notin J} F(v)\| = O_n(e^{-c' t^{3/8}})\) (since \(2 \cdot \frac{3}{4} - \frac{9}{8} = \frac{3}{8}\)). For the selected vector \(f\), subtracting \(S(t+w)\) from \(S(t)\) shows that the strip \(x \in [t, t+w]\) alone carries squared norm at least \(1/2 - o(1)\) in \(F(f)\).

For every available prime \(\sqrt{P} \le p \le P\), conjugating the local operator relations \eqref{eq:triangular-elim}--\eqref{eq:Lp-annihilator} by the exponential weight \(e^{\sigma(x-t)/2}\) effects the tilted replacements
\begin{equation}\label{eq:tilted-ops}
  \begin{aligned}
  A_i &\longmapsto p^{-\sigma i/(2m)} A_i, \qquad &
  C_j &\longmapsto p^{-\sigma j/(2k)} C_j, \\
  X_i &\longmapsto p^{\sigma i/(2m)} X_i, \qquad &
  Y_j &\longmapsto p^{\sigma j/(2k)} Y_j, \qquad &
  L_p &\longmapsto p^{\sigma/2} L_p.
  \end{aligned}
\end{equation}
On the localized vectors \(F(v)\) (using \eqref{eq:triangular-elim}--\eqref{eq:monic-XY} on a single phase component and \eqref{eq:Lp-annihilator} on \(f\) as well), these tilted relations hold up to \(L^2\) norm errors \(O_{n,B}(P^{-B})\) for every fixed \(B > 0\). The signs in \eqref{eq:tilted-ops} match the evaluation displacements of Section~\ref{sec:shifts}, and any fixed word propagates by \(O_n(\log P)\) in both \(x\) and \(\log D_k\) with operator norm and coefficients bounded by \(P^{O_n(1)}\).

At distance greater than the propagation bound from the boundary of \(\{D_k > 1,\, t/2 \le x \le 2t\}\) the original relations hold exactly or every term vanishes. Near the boundary, only retained inputs within twice that distance can contribute. At the two ends \(x = t/2\) and \(x = 2t\), inequality \eqref{eq:Su-decay} saves \(\exp(-c'' t^{7/8})\) in squared norm up to polynomial factors, beating every power of \(P = \exp(t^{3/4})\) since \(7/8 > 3/4\). At the gap boundary \(1 < D_k \le P^{O_n(1)}\), applying \eqref{eq:gap-boundary} on each retained strip \([u, u+1]\) and \eqref{eq:Su-decay} at \((1+c_1)u\) saves \(\exp(-\sigma c_1 u)\) after tilting, again absorbing all fixed powers of \(P\). Thus we never have to estimate a marked norm on \(D_k \le 1\), where the mark may cease to be unique.

\begin{lemma}[Exclusion of large Satake parameters]\label{lem:satake-exclusion}
Along the hypothetical escaping sequence \(t \to \infty\), uniformly over all available primes \(\sqrt{P} \le p \le P\), eventually
\begin{equation}\label{eq:R-bound}
  R < p^{\delta/(2l) + \epsilon}, \qquad l = \min(k,m).
\end{equation}
\end{lemma}

\begin{proof}
Suppose to the contrary that \eqref{eq:R-bound} fails at a prime \(p \in [\sqrt{P}, P]\) along a subsequence. Decompose \(f\) at that prime into at most \(n\) orthogonal elementary-character components as in Section~\ref{sec:correspondences}. Since \(\|F(f)\| \ge 1/2\), at least one component \(v\) satisfies \(\|F(v)\| \ge 1/(2n)\); put \(u = F(v)/\|F(v)\|\). For either backward family \(T_i'\) of block size \(a \in \{m,k\}\), define
\[
  B_i = q^i T_i', \qquad q = \frac{p^{\sigma/(2a)}}{R} \le p^{-\epsilon}, \qquad B_0 = 1,
\]
using both families simultaneously. Because \(\sigma < \delta\) and \(a \ge l\), the bound \(q \le p^{-\epsilon}\) holds for both \(a = m\) and \(a = k\). Iterating Proposition~\ref{prop:signed-boundary} yields, for every vector \(y\) in the integral-character space,
\begin{equation}\label{eq:Bi-adjoint}
  \|B_i^* y\| \le C_n \sum_{0 \le j \le i} q^{i-j} \|B_j y\|.
\end{equation}
Twisting the monic relations \eqref{eq:monic-XY} via \eqref{eq:tilted-ops} and dividing by the matching power of \(R\) yields monic recurrences on \(u\) for each individual \(B_i\), of bounded degree and bounded coefficients, with errors \(O_{n,B}(P^{-B})\): the scaled roots are \(e_i/R^i\) on the respective lists, so no separation of Satake parameters is needed.

The monic recurrences reduce products of the commuting letters \(B_i\) from both families to a finite list. They do not immediately give an \(O_n(1)\) bound for the norms of those products on \(u\). Let \(H_0 \ge 1\) be the maximum of \(\|W u\|\) over the normal monomials \(W\), including the empty word, in which each exponent is below the degree of the corresponding recurrence. Commutativity and monic reduction bound the norm of every word of bounded length by \(O_n(H_0)\), up to errors \(O_{n,B}(P^{-B})\) multiplied by at most \(P^{O_n(1)}\). By \eqref{eq:Bi-adjoint} and Cauchy--Schwarz, for each such word \(V\),
\[
  \|B_i V u\|^2 \le \|V u\| \, \|B_i^* B_i V u\| \ll_n H_0 \|V u\|.
\]
Inducting on the word length \(d\) yields \(\|W u\| = O_{n,d}(H_0^{1 - 2^{-d}})\). Applying this to a maximizing normal monomial (whose length is bounded solely in terms of \(n\)) forces \(H_0 = O_n(1)\). By \eqref{eq:Bi-adjoint}, applying one additional adjoint to any bounded-length word on \(u\) also costs \(O_n(1)\).

An operator norm estimate could magnify the tail outside the band. We claim instead that for every bounded-length word \(V\), the vector \(Vu\) remains concentrated up to \(o(1)\) inside the height band \(J\) translated by the sum of the backward displacements of its letters. For any measurable set \(I\) in the output height coordinate, Cauchy--Schwarz gives
\[
  \|\mathbf{1}_I B_i V u\|^2
  = \langle B_i^* \mathbf{1}_I B_i V u, V u \rangle
  \le \|\mathbf{1}_{I - (i/a)\log p} V u\| \, \|B_i^* B_i V u\|,
\]
because \(B_i\) reads the input at \(x-(i/a)\log p\), so it shifts support to the right by \((i/a)\log p\). Applying this successively to complements of shifted bands avoids multiplying the tail outside \(J\) by any power of \(p\).

For each generator \(B_i\) (\(i > 0\)), consecutive powers are shifted by \((i/a)\log p\), which is at least \((\log P)/(2\max(k,m))\) and therefore strictly exceeds the band width \(2w = t^{3/4}/(10n) = (\log P)/(10n)\); hence the shifted power bands are pairwise disjoint. Projecting the degree-\(e\) monic recurrence for \(B_i\) onto the highest shifted band \(J + e(i/a)\log p\) forces \(\|B_i^e u\| = o(1)\). If \(\|B_i^j u\| = o(1)\) for some \(j \ge 2\), then \eqref{eq:Bi-adjoint} gives \(\|B_i^* B_i^{j-1} u\| = o(1)\) (every lower term carries a factor \(q \le p^{-\epsilon}\)), and pairing with \(B_i^{j-2} u\) gives \(\|B_i^{j-1} u\|^2 = \langle B_i^* B_i^{j-1} u, B_i^{j-2} u \rangle = o(1)\). Descending to \(j = 1\) shows \(\|B_i u\| + \|B_i^* u\| = o(1)\), and the preceding Cauchy--Schwarz bound implies that every fixed nonempty backward word of positive indices has norm \(o(1)\) on \(u\).

For a root \(-1/\alpha\) of \(\Lambda(z) = 0\) with \(|\alpha| = R\) we have \(1 \le \sum_{s=1}^n |\lambda_s| / R^s\), so some \(1 \le s \le n\) satisfies \(|\lambda_s| / R^s \ge 1/n\). Dividing the first tilted relation in \eqref{eq:triangular-elim} at index \(s\) by \(R^s\) gives on the left \(p^{-\sigma s/m} B_s^* u\) in the upper family if \(s \le m\) and zero if \(s > m\), hence norm \(o(1)\). On the right the constant term \((\lambda_s / R^s) u\) has norm at least \(1/n\). Every other term contains a nonempty backward word on \(u\) with coefficient bounded by weighted homogeneity, hence is \(o(1)\). This contradiction proves \eqref{eq:R-bound}.
\end{proof}

\section{The prime sum and proof of Theorem~\ref{thm:cusp}}\label{sec:prime-sum}

The bound is independent of phase, so we can sum over primes on the unsplit vector \(u = F(f)/\|F(f)\|\). Dividing \eqref{eq:Lp-annihilator} by its unit-modulus constant term, twisting by \eqref{eq:tilted-ops} and padding by zeros to degree \(H_*\) gives, for each available prime \(p \in [\sqrt{P}, P]\),
\begin{equation}\label{eq:prime-poly}
  \sum_{i=0}^{H_*} d_{p,i} L_p^i u = r_p, \qquad
  d_{p,0} = 1, \qquad
  \sup_p \|r_p\| = o(1), \qquad
  |d_{p,i}|^2 \ll_n P^{13/16}.
\end{equation}
To verify the last bound, write \(h = h_k \le H_*\) and combine \eqref{eq:two-ended-bound} with Lemma~\ref{lem:satake-exclusion} and the positive tilt sign in \eqref{eq:tilted-ops}. After squaring and tilting, the exponent of \(p\) in \(|d_{p,i}|^2\) is at most
\[
  (\delta + 2l\epsilon)\min(i, h-i) + \delta i
  \le (\delta + l\epsilon) h
  \le \Bigl(\frac{3}{4 H_*} + \frac{n/2}{8 n H_*}\Bigr) H_*
  = \frac{13}{16}.
\]
There is no extra phase factor in the root exponent: the positive tilt costs \(\delta i\), offset at large \(i\) by the complementary bound.

The fixed-progression prime number theorem (Bennett, Martin, O'Bryant and Rechnitzer, \emph{Illinois J. Math.} \textbf{62} (2018), 427--532; Theorem~1.3 in arXiv:1802.00085, p.~5) gives \(J_0'\gg_M P/\log P\) available primes in \([\sqrt P,P]\) after the fixed omissions. The sum of the squared coefficients on the surviving shifts may vary with the divisibility class. We normalize it separately on each class by means of the operator
\[
  W = \sum_{p} \sum_{i=0}^{H_*} |d_{p,i}|^2 Q_{p,i} \ge J_0' \, \mathrm{Id},
\]
where the lower bound comes from the \(i = 0\) terms, since \(Q_{p,0} = \mathrm{Id}\). The projections \(Q_{p,i}\) commute across the entire prime window. We decompose the space simultaneously using the orthogonal differences \(Q_{p,e} - Q_{p,e+1}\) (\(e \in \mathbb{Z}_{\ge 0}\)) and the infinite-divisibility intersection \(\bigcap_{e \ge 0} Q_{p,e}\). Label each joint sector by \((e_p)\) with \(e_p \in \mathbb{Z}_{\ge 0} \cup \{\infty\}\). By \eqref{eq:LpZ-Qpi}, on \(e_p \ge i\) the isometry \(L_p^i\) subtracts \(i\) from the \(p\)-coordinate alone (fixing \(\infty\)) and shifts height by \(+i \log p\); on \(e_p < i\) it vanishes. A surviving \(L_p^i\) therefore changes the eigenvalue of \(W\) by at most \((H_* + 1)\max_{p,j} |d_{p,j}|^2 \ll_n P^{13/16} = o(J_0')\). Hence the inverse weights \(W^{-1}\) change by a relative factor \(1 + o(1)\) uniformly, even at infinite divisibility.

Projecting \eqref{eq:prime-poly} onto \(J + i\log p\) singles out the \(i\)-th term: all terms with \(j \ne i\) read the input outside the original band. We move these terms to the right, apply \(W^{-1/2}\) and sum squared norms over all available \(p \in [\sqrt{P}, P]\) and \(0 \le i \le H_*\). Transporting the left-hand side back to the input via the isometry \(L_p^i\) on \(Q_{p,i}\) and the uniform stability of \(W^{-1}\) yields
\[
  \bigl(1 + o(1)\bigr) \sum_{p,i} |d_{p,i}|^2 \|W^{-1/2} Q_{p,i} \mathbf{1}_J u\|^2
  = \bigl(1 + o(1)\bigr) \|\mathbf{1}_J u\|^2 = 1 + o(1).
\]
On the right-hand side, apply Cauchy--Schwarz across the at most \(H_* + 1\) terms. For each \(j \ne i\), the input to \(L_p^j\) landing in \(J + i\log p\) lies in \(J + (i-j)\log p \subseteq J^c\), since \mbox{\(\log p\ge(\log P)/2>2w\)}. Enlarging each such region to \(J^c\) at fixed \(i\) and summing over \(p, j\) gives a quadratic form bounded by \((1 + o(1))\|\mathbf{1}_{J^c} u\|^2 = o(1)\). The residual terms contribute at most \((H_* + 1)\sup_p \|r_p\|^2 = o(1)\) before the Cauchy--Schwarz multiplier (since \(W^{-1} \le (J_0')^{-1}\)). The right-hand side is therefore \(o(1)\), contradicting \(1 + o(1)\).

\begin{proof}[Proof of Theorem~\ref{thm:cusp}]
The contradiction above implies that the positions \(t\) where \(G(t) > 0\) comes within a factor \(2\) of its supremum are bounded above by a constant \(t_0(n,M,E)\) independent of \(L\) and the Hecke character. Since \(S(t) \le 1\) universally, it follows that \(\sup_{t \ge 0} G(t) \le 2 e^{\delta t_0(n,M,E)}\), whence
\begin{equation}\label{eq:St-bound}
  S(t) \ll_{n,M} \exp\bigl\{-\delta t + (1+t)^{7/8}\bigr\} \ll_n e^{-t/(2 H_*)}
\end{equation}
uniformly in \(L\) and the Hecke character (with the same allowed dependence on any fixed exceptional set of primes). If \(\ell_1(\Lambda_g) < H^{-1}\), then \(U_* \ge u_1 / b_1 > (\log H) / b_1\). For large \(H\), a maximizing index \(k\) satisfies \(D_k > 1\) and \(x_k \ge U_* - O_n(1)\), so \eqref{eq:St-bound} yields \eqref{eq:cusp-tail} for all smooth cuspidal vectors of finite first Sobolev norm. In particular, for every \(0 < \beta < \eta_n\), the \(\beta\)-moment of \(\htfn\) is uniformly bounded, by integrating \eqref{eq:cusp-tail}. For a general unit Hecke vector \(f \in L^2_{\mathrm{cusp}}(X)\), right convolution by a smooth approximate identity of compact support on \(G\) preserves cuspidality and the Hecke equations. The resulting vectors have finite first Sobolev norm and converge to \(f\) in \(L^2(X)\). After normalization their squared moduli converge in \(L^1\), proving \eqref{eq:cusp-tail}.
\end{proof}

To compare \eqref{eq:cusp-tail} with heights in a Siegel set, write \(g = u a k_\infty\) with bounded upper-triangular unipotent \(u\), positive diagonal \(a = \diag(a_1,\ldots,a_n)\), and simple-root ratios \(\alpha_j = a_j/a_{j+1} \ge c_n > 0\). The last \(k\) rows span a sublattice of covolume \(1/y_{n-k}\), where
\begin{equation}\label{eq:siegel-coords}
  \log y_i = \log \prod_{j=1}^i a_j
  = \sum_{s=1}^{n-1} \Bigl(\min(i,s) - \frac{is}{n}\Bigr) \log \alpha_s,
  \qquad
  dm_X \propto \prod_{s=1}^{n-1} \alpha_s^{-s(n-s)} \, d\log\alpha_s \, du \, dk_\infty
\end{equation}
locally, by the inverse triangular Jacobian \(\prod_{i<j} a_j/a_i\). A primitive rank-\(k\) sublattice has covolume \(\gg_n \prod_{j=1}^k \ell_j\) by reduction, so \(U_* \ge (\log y_i)/b_i - O_n(1)\) and \(U_* \ge \log \alpha_i - O_n(1)\). Thus \eqref{eq:St-bound} bounds the mass on the image of \(\{\alpha_i > V\}\) by \(O_{n,M}(V^{-1/(2H_*)})\) and on that of \(\{y_i > V\}\) by \(O_{n,M}(V^{-1/(2b_i H_*)})\), with no upper bound on the other roots. A union over cuts covers escape along every proper standard parabolic, and finitely many level translates suffice by reduction. Bounded-height sets are relatively compact by the reduced-basis bounds. For a weak-\(*\) limit \(\mu\) in the one-point compactification of \(X\), Portmanteau bounds the mass of the open set \(\{\infty\} \cup \{\htfn > H\}\) by the right side of \eqref{eq:cusp-tail}. Letting \(H \to \infty\) gives \(\mu(X) = 1\) as asserted in Theorem~\ref{thm:rigidity}.

\section{A finite Hecke test for returns}\label{sec:return-test}

Tightness tells us how much mass remains, but not where it can concentrate. For this we count the Hecke branches that return to an open set in \(G\). The resulting estimate holds for joint Hecke vectors in \(L^2\) even without the cuspidality used in \eqref{eq:cusp-tail}. In Sections~\ref{sec:return-test}\,--\,\ref{sec:tarski} we work on \(X_0 = \Gamma_0 \backslash G\), with projection \(\pi : G \to X_0\), and write \(\nu = |f|^2 m_{X_0}\) for the measure of a unit joint Hecke vector.

At an available prime \(p \equiv 1 \pmod M\), let \(A_{p,h}\) denote the Hecke operator summing over sublattices with cyclic quotient of order \(p^h\), normalized by \(p^{-h(n-1)/2}\). We restrict to the finite length set \(\mathcal{H} = \{n, 2n, \ldots, n^2\}\), so that after scaling by \(p^{-h/n}\) every representative has determinant one. Denote the corresponding local decreasing elementary-divisor exponent tuples by
\[
  c_h = (h,0,\ldots,0) - \frac{h}{n}\mathbf{1}, \qquad
  c_h^\vee = (-c_{h,n},\ldots,-c_{h,1}), \qquad
  s_a = (a,0,\ldots,0,-a).
\]
In the calculation at one prime write \(q = 1/p\). To amplify without knowing the Hecke character, it suffices to show that for every sufficiently large available prime \(p\), at least one \(h \in \mathcal{H}\) produces an eigenvalue of \(A_{p,h}\) of modulus at least \(c(n) > 0\) on our joint Hecke vector.

Consider any elementary eigenvalue system of Section~\ref{sec:correspondences}, and let \(u_h\) be its eigenvalue for \(A_{p,h}\). The formal generating series of \emph{all} index-\(p^h\) sublattices with weight \(p^{-h(n-1)/2}\) is the reciprocal of \(\sum_{s=0}^n T_s(-z)^s\): indeed, at any nontrivial endpoint lattice whose quotient has generator rank \(r \ge 1\), factoring out the common weight leaves the Gaussian sum
\[
  \sum_{s=0}^r \qbinom{r}{s}{p} (-1)^s p^{s(s-1)/2}
  = \prod_{i=0}^{r-1} (1 - p^i) = 0,
\]
by the \(q\)-binomial theorem (Gaussian recursion). Replacing \(-z\) by \(-qz\) in the numerator factor leaves \(1 - q\) for generator rank \(r = 1\) and \(0\) for every \(r \ge 2\). Consequently, the cyclic operators \(A_{p,h}\) are polynomials in the elementary operators \(T_s\) and obey the generating-function identity
\begin{equation}\label{eq:cyclic-gf}
  1 + (1-q)\sum_{h \ge 1} u_h z^h
  = \frac{\prod_{i=1}^n (1 - q\alpha_i z)}{\prod_{i=1}^n (1 - \alpha_i z)}.
\end{equation}
If \(\max_{h \in \mathcal{H}} |u_h| \to 0\) along a sequence of primes \(p \to \infty\), pass to a subsequence where \(\alpha_i / R \to \beta_i\) with \(\max_i |\beta_i| = 1\). Dividing the \(z^h\)-coefficient of \eqref{eq:cyclic-gf} by \(R^h\) forces the coefficients of \(z^h\) (\(h \in \mathcal{H}\)) in \(\prod_{i=1}^n (1 - \beta_i z)^{-1}\) to vanish. Averaging \(\prod_{i=1}^n (1 - \beta_i z)^{-1}\) over the \(n\)-th roots of unity yields a rational function in \(w = z^n\) whose denominator divides \(\prod_{i=1}^n (1 - \beta_i^n w)\) (of degree at most \(n\)) and whose numerator has degree at most \(n\). Because \(\max_i |\beta_i| = 1\), every summand tends to zero at infinity. But vanishing of the coefficients at \(w^1, \ldots, w^n\) with constant term \(1\) would make the numerator and denominator identical. This contradiction gives the required lower bound. Since \(h \in \mathcal{H}\) is a multiple of \(n\), each \(A_{p,h}\) is a determinant-one correspondence and acts scalarly on the unsplit vector.

At a single prime \(p\), let \(S_{p,a}\) be the type-\(s_a\) correspondence with coefficient \(p^{-a(n-1)}\). We have the exact composition formula
\begin{equation}\label{eq:Aph-adjoint}
  A_{p,h} A_{p,h}^*
  = \bigl(1 + q + \dots + q^{n-1}\bigr)\mathrm{Id}
    + (1-q)\sum_{a=1}^{h-1} S_{p,a} + S_{p,h}.
\end{equation}
To verify \eqref{eq:Aph-adjoint}, observe that two equal-covolume lattices \(L, L'\) containing a common sublattice \(B\) with cyclic quotients of order \(p^h\) have intersection \(I = L \cap L'\) for which both \(L/I\) and \(L'/I\) are cyclic of the same order \(p^a\) (\(0 \le a \le h\)), yielding precisely type \(s_a\) (or the identity for \(a = 0\)) by elementary divisors. For \(a = 0\) (identity), counting primitive linear functionals modulo \(p^h\) up to units yields \((p^{nh} - p^{n(h-1)})/(p^h - p^{h-1}) = p^{h(n-1)}(1 + q + \dots + q^{n-1})\). For \(a = h\), we must have \(B = I\), giving a single choice. For \(0 < a < h\), a surjection from \(I/p^{h-a}I\) to \(\mathbb{Z}/p^{h-a}\mathbb{Z}\) yields cyclic quotients \(L/B \simeq L'/B \simeq \mathbb{Z}/p^h\mathbb{Z}\) if and only if it evaluates to a unit on \(p^a\) times each of the two endpoint generators (which occupy two distinct basis directions of \(I\) in elementary coordinates). Counting such surjections and dividing by units gives \(p^{(n-1)(h-a)}(1-q)\) choices; multiplying by the normalization \(p^{-h(n-1)}\) establishes \eqref{eq:Aph-adjoint}.

In the return count the two prime indices are independent. For bounded open \(W \subset G\) and a nonempty finite set \(\mathcal{P}\) of available primes, let \(N_W(p : s_a)\) and \(N_W(p : c_h, q : c_j^\vee)\) (\(p \ne q\)) count the distinct local row lattices \(\mathbb{Z}_p^n r\) and pairs \((\mathbb{Z}_p^n r, \mathbb{Z}_q^n r)\), respectively, arising from rational matrices \(r \in \mathrm{SL}_n(\mathbb{Q}) \cap W W^{-1}\) of the indicated types and lying in \(\mathrm{GL}_n(\mathbb{Z}_\ell)\) at all other primes \(\ell\). Dropping the level condition can only increase the counts. Put
\begin{equation}\label{eq:B-def}
  \begin{split}
    \mathcal{B}(W,\mathcal{P}) = |\mathcal{P}|^{-2}\Biggl[
      &\sum_{p \in \mathcal{P}} \biggl(2 + \sum_{a=1}^{n^2} p^{-a(n-1)} N_W(p : s_a)\biggr) \\
      &+ \sum_{\substack{p,q \in \mathcal{P} \\ p \ne q}} \sum_{h,j \in \mathcal{H}}
         p^{-h(n-1)/2} q^{-j(n-1)/2} N_W(p : c_h, q : c_j^\vee)
    \Biggr].
  \end{split}
\end{equation}
Since \(h(n-1)/2\) is integral for \(h \in \mathcal{H}\), the weights in \eqref{eq:B-def} are rational.

\begin{proposition}[Finite return inequality]\label{prop:return-test}
There exists a constant \(C_n > 0\) depending only on \(n\) such that for every unit joint Hecke vector \(f \in L^2(X_0)\) with probability density \(\nu = |f|^2 m_{X_0}\), every bounded open set \(W \subset G\), and every nonempty finite set \(\mathcal{P}\) of available primes,
\begin{equation}\label{eq:return-bound}
  \nu(\pi W) \le C_n\, \mathcal{B}(W,\mathcal{P}).
\end{equation}
\end{proposition}

\begin{proof}
The lower bound just proved allows us, for each sufficiently large prime \(p \in \mathcal{P}\), to choose \(h_p \in \mathcal{H}\) with \(|u_{h_p}(p)| \ge c(n)\) and a unit phase \(\omega_p\) aligning the eigenvalues. Summing only over these primes, put \(T = \sum_{p} \omega_p A_{p,h_p}\). If fewer than half of the primes in \(\mathcal{P}\) exceed the threshold \(p_0(n)\), then \(|\mathcal{P}| \ll_n 1\) and the constant \(2\) in the diagonal bracket of \eqref{eq:B-def} already gives \(\mathcal{B}(W,\mathcal{P}) \gg_n 1 \ge \nu(\pi W)\). Otherwise, \(Tf = \lambda_T f\) with \(|\lambda_T|^2 \gg_n |\mathcal{P}|^2\), and hence
\[
  \nu(\pi W) = \|\mathbf{1}_{\pi W} f\|_2^2
  \ll_n |\mathcal{P}|^{-2} \|\mathbf{1}_{\pi W} T f\|_2^2
  \le |\mathcal{P}|^{-2} \|\mathbf{1}_{\pi W} T T^* \mathbf{1}_{\pi W}\|_{\mathrm{op}}.
\]
For \(g \in W\) a branch of \(A_{p,h_p} A_{q,h_q}^*\) returning to \(\pi W\) has, after left translation by an element of \(\Gamma_0\), a representative \(r \in \mathrm{SL}_n(\mathbb{Q}) \cap W W^{-1}\). At fixed type the local lattices determine the branch, also with endpoints reversed. For distinct primes \(p \ne q\) each tuple gives just one chain. At equal primes \(p = q\) we use \eqref{eq:Aph-adjoint} (in the bound \(1 + q + \dots + q^{n-1} < 2\) we use the reciprocal-prime notation of that formula, not the second prime in the return count).

Discarding the phases gives a symmetric nonnegative majorant with row and column sums bounded by the bracket in \eqref{eq:B-def}. The Schur test, by Cauchy--Schwarz on the covering sheets and local Haar invariance, gives the same bound for the operator norm. This proves \eqref{eq:return-bound}.
\end{proof}

We need \eqref{eq:return-bound} only when \(W\) is a finite union of intersections of \(G\) with bounded open rational boxes. In that case \(\mathcal{B}(W,\mathcal{P})\) is computable. Cofactors bound the entries in \(W W^{-1}\), and the prescribed negative local exponents bound the denominators. This leaves finitely many numerators. Membership in \(W W^{-1}\) is an existential condition over the reals. The \(p\)-adic valuations of minors give the local types, and integrality and invertibility of the relative matrix test equality of local row lattices. In particular, \eqref{eq:return-bound} is a condition on a Borel probability \(\rho\) on \(X_0\) that makes no reference to a Hecke vector. We allow any fixed finite multiplier \(C\) in place of \(C_n\).

\section{\texorpdfstring{T\kern.08em wo}{Two} consequences of the finite return tests}\label{sec:consequences}

Let \(\rho\) be a Borel probability on \(X_0\) satisfying \eqref{eq:return-bound} for all such unions of boxes with the same finite multiplier \(C\) in place of \(C_n\). Any compact set in an open subset of \(G\) admits a finite cover by rational boxes inside that subset. We can therefore apply \eqref{eq:return-bound} to thin neighborhoods of two kinds. Near a diagonal piece the returns must commute with one another. Near an equal-block orbit they need only commute with one fixed matrix.

\subsection{Small neighborhoods of diagonal pieces}\label{sec:diag-tubes}

\begin{proposition}[Diagonal tube decay]\label{prop:diag-tubes}
Fix bounds on \(\|g\|, \|g^{-1}\|\) and a compact diagonal subset \(A_0 \subset A\). Set \(B = 100 n^6\). For all sufficiently large \(P\) (depending on these bounds, \(n\), and \(M\)), the \(\pi\)-image of the closed matrix \(P^{-B}\)-neighborhood in \(G\) of \(g A_0\) satisfies
\begin{equation}\label{eq:diag-tube}
  \rho\bigl(\pi(\mathcal{N}_{P^{-B}}(g A_0))\bigr)
  \ll_{C,n,M} \frac{\log P}{P}.
\end{equation}
\end{proposition}

\begin{proof}
By compactness the closed \(P^{-B}\)-neighborhood admits a finite rational box cover \(W\) inside twice that radius. Start with all available \(p \in [P, 2P]\) satisfying \(p \equiv 1 \pmod M\). Each return \(r \in \mathrm{SL}_n(\mathbb{Q}) \cap W W^{-1}\) in \eqref{eq:B-def} has bounded entries and denominator at most \(P^D\), where \(D = 4n^2\) suffices by the prescribed exponents. The off-diagonal entries of \(g^{-1} r g\) are \(O(P^{-B})\).

We need one semisimple algebra for the whole prime interval, uniformly in the torus. Two returns \(r_1, r_2\) commute for large \(P\): the entries of \([r_1, r_2]\) are \(O(P^{-B})\) by near-diagonality in the \(g\)-frame, with denominator at most \(P^{2D}\), and \(B = 100n^6 > 2D\). To exclude Jordan blocks we need the entire algebra. Products of at most \(n^2\) returns, including \(I\), span it by dimension stabilization in \(\Mat_n(\mathbb{Q})\). This unital \(\mathbb{Q}\)-algebra \(\mathcal{A}\) has a spanning list with bounded entries, off-diagonal \(g\)-frame entries \(O(P^{-B})\) and denominators at most \(P^{D n^2}\).

Choose a \(\mathbb{Q}\)-basis of \(\mathcal{A}\) of size \(d \le n^2\) from this list. Its \(n^2 \times d\) matrix of columns has a nonzero \(d \times d\) minor, of modulus at least \(P^{-D n^2 d} \ge P^{-D n^4}\) by clearing column denominators. By Cramer's rule unit vectors in \(\mathcal{A} \otimes_{\mathbb{Q}} \mathbb{C}\) have coefficients \(O(P^{D n^4})\), hence off-diagonal entries \(O(P^{D n^4 - B}) = o(1)\) in the \(g\)-frame since \(D n^4 = 4n^6 < 100n^6 = B\). Since the frames and their inverses are bounded, unit nilpotents in \(\mathcal{A} \otimes_{\mathbb{Q}} \mathbb{C}\) would have a subsequence converging in these frames to a nonzero diagonal nilpotent, a contradiction. Thus \(\mathcal{A}\) is simultaneously diagonalizable over \(\mathbb{C}\): any nondiagonalizable element would generate a nonzero nilpotent in its polynomial algebra.

To find an integral \(b \in \mathcal{A}\) separating the joint eigenspaces of \(\mathcal{A}\), take basis coefficients in \(\{0,\ldots,n^2\}\). The grid cannot be covered by the at most \(\binom{n}{2}\) hyperplanes of coincident characters. Clearing denominators gives \(b\) with entries \(P^{O_n(1)}\). Interpolation over \(\mathbb{C}\) and dimension comparison give \(\mathcal{A} = \mathbb{Q}[b]\). The monic integral squarefree part of the characteristic polynomial of \(b\) has nonzero discriminant of size \(P^{O_n(1)}\). Discard the \(O_n(1)\) primes in \([P, 2P]\) dividing it, leaving \(\mathcal{P}\). Thus \(b\) was chosen using all returns before restricting the primes to \(\mathcal{P}\).

For \(p \in \mathcal{P}\) extend scalars to the integers of a splitting field of \(b\) over \(\mathbb{Q}_p\). Distinct eigenvalues of \(b\) differ by \(p\)-adic units, so the spectral projectors are integral. Each return \(r \in \mathcal{A}\) acts by scalars on the summands. In an adapted integral basis their valuations determine the extended lattice and are a permutation of the exponents of \(r\). Thus there are at most \(n!\) lattices per type: equality descends to \(\mathbb{Z}_p\) by the relative-matrix criterion. The prime number theorem gives \(|\mathcal{P}| \gg_M P / \log P\). In \eqref{eq:B-def} each diagonal term is \(O_n(1)\) and each off-diagonal weight product is \(O_n(P^{-n(n-1)})\). Hence \eqref{eq:return-bound} gives \eqref{eq:diag-tube}.
\end{proof}

\subsection{Equal-block orbits}\label{sec:equal-block}

\begin{proposition}[Vanishing mass on rational equal-block orbits]\label{prop:equal-block}
Let \(H \subset G\) be the intersection of \(G\) with a coordinate block-diagonal subgroup consisting of \(r \ge 2\) blocks each of equal size \(d = n/r\). Suppose there exist distinct complex scalars \(\lambda_1, \ldots, \lambda_r\) and \(g \in G\) such that
\begin{equation}\label{eq:rational-b}
  b = g \, \diag(\lambda_1 I_d, \ldots, \lambda_r I_d) \, g^{-1} \in \Mat_n(\mathbb{Q}).
\end{equation}
Then \(\rho(\pi(gH)) = 0\). More precisely, every fixed compact subset of \(gH\) has its \(P^{-B}\)-neighborhood bounded by \eqref{eq:diag-tube} for all sufficiently large \(P\) depending on \(b\), \(g\), and the compact piece.
\end{proposition}

\begin{proof}
Multiplying \(b\) by a fixed denominator does not change its centralizer, so we may assume \(b \in \Mat_n(\mathbb{Z})\). For a bounded rational box union \(W\) inside twice the \(P^{-B}\)-neighborhood of a fixed compact piece of \(gH\), every rational return matrix \(r \in \mathrm{SL}_n(\mathbb{Q}) \cap W W^{-1}\) in \eqref{eq:B-def} has commutator \([r, b] = O_{b,g,H_0}(P^{-B})\) and denominator at most \(P^D\) (with \(D = 4n^2 < B\)). Hence \(r\) commutes exactly with \(b\) for large \(P\), and its local row lattice \(\mathbb{Z}_p^n r\) is stable under right multiplication by \(b\). Exclude the finitely many primes dividing the discriminant of the squarefree characteristic factor of \(b\).

At any remaining available prime \(p\), a \(b\)-stable cyclic sublattice of index \(p^h\) of the standard lattice \(L = \mathbb{Z}_p^n\) is the kernel of a primitive linear functional modulo \(p^h\) (unique up to \(p\)-adic units) whose column vector is an eigenvector of \(b\) modulo \(p^h\). By primitivity and semisimplicity, its eigenvalue is a root of the squarefree factor of \(b\) modulo \(p^h\); there are at most \(r\) roots modulo \(p\), each lifting uniquely (the next digit solves a linear equation with unit derivative), and for each root the corresponding eigenspace is a free \(\mathbb{Z}_p\)-summand of rank \(d\) (by splitting off the lifted linear factor over \(\mathbb{Z}_p\)). Thus the number of \(b\)-stable cyclic sublattices of index \(p^h\) is at most
\[
  r \, \frac{p^{hd} - p^{(h-1)d}}{p^h - p^{h-1}} \ll_n p^{h(d-1)}.
\]
By duality, the same bound holds for \(b\)-stable cyclic enlargements, and scalar powers of \(p\) leave the count unchanged. For type \(s_a\), the intersection \(I = L \cap L'\) and sum \(S = L + L'\) are \(b\)-stable cyclic modifications of \(L\) of length \(a\). Once \(I\) and \(S\) are fixed, \(L'/I\) is a complement of \(L/I\) in \(S/I \simeq (\mathbb{Z}/p^a\mathbb{Z})^2\); if at least one complement exists, the number of complements is bounded by \(|\mathrm{Hom}(\mathbb{Z}/p^a\mathbb{Z}, \mathbb{Z}/p^a\mathbb{Z})| = p^a\). Multiplying by the normalizations in \eqref{eq:B-def} gives the two bounds
\begin{equation}\label{eq:block-exponents}
  p^{h(d-1) - h(n-1)/2} \le p^{-h/2}, \qquad
  p^{2a(d-1) + a - a(n-1)} \le 1,
\end{equation}
because \(2d \le n\) (with equality in the second bound precisely in the balanced two-block case \(d = n/2\)). Even in this case there is a saving: the type-\(s_a\) terms occur only on the same-prime diagonal of \eqref{eq:B-def}, contributing \(O_n(|\mathcal{P}|)\) against the normalization \(|\mathcal{P}|^{-2}\), while the off-diagonal cyclic terms decay by \(p^{-h/2} q^{-j/2} \le P^{-n}\). Applying \eqref{eq:return-bound} yields the neighborhood decay bound \eqref{eq:diag-tube}, and exhausting \(gH\) by countably many compact pieces gives \(\rho(\pi(gH)) = 0\).
\end{proof}

\section{\texorpdfstring{F\kern.035em rom}{From} finite return tests to Haar and maximal entropy}\label{sec:rigidity-entropy}

The two estimates play different roles. The first bounds the mass of a long two-sided itinerary; the second excludes proper homogeneous components. To use them we need only \(A\)-invariance, the return tests \eqref{eq:return-bound} and an integrable logarithmic height.

\begin{theorem}[Abstract rigidity criterion]\label{thm:abstract-rigidity}
Let \(\rho\) be an \(A\)-invariant Borel probability measure on \(X_0\) satisfying \(\int_{X_0} \log \htfn \, d\rho < \infty\) and obeying \eqref{eq:return-bound} (with some fixed finite multiplier \(C\)) for all finite unions of bounded open rational boxes \(W\) and all nonempty finite sets \(\mathcal{P}\) of available primes. Then \(\rho = m_{X_0}\).
\end{theorem}

\begin{proof}
Measure classification requires positive entropy on almost every component, not just on average. Fix a regular \(a = a_x \in A\) with \(\gamma = \min_{i \ne l} |x_i - x_l| > 0\). Give \(G\) a left-invariant Riemannian metric and \(X_0\) the quotient metric. By Section~\ref{sec:marked-gaps} and finiteness of the cover, points of height \(H\) admit representatives \(g \in G\) with \(\|g\|, \|g^{-1}\| \ll_{n,M} H^{O_n(1)}\). Thus the injectivity radius at height \(H\) is \(\gg_{n,M} H^{-C_n'}\): conjugating back a sufficiently small displacement gives an integral matrix close enough to the identity to equal it. Translation by \(a^{\pm 1}\) changes height by a bounded factor.

To adapt the partition to the injectivity radius, we divide \(X_0\) into shells \(2^s \le \htfn < 2^{s+1}\) (\(s \ge 0\)). Covering bounded representatives in shell \(s\) by a matrix-entry grid of mesh a suitable power of \(2^{-s}\) and disjointifying produces a countable measurable partition \(\mathcal{D}\) of \(X_0\) whose pieces in shell \(s\) have quotient diameter at most \(\epsilon 2^{-C' s}\) and number at most \(\exp(O(s+1))\). Choosing \(C'\) large and \(\epsilon > 0\) small depending on \(a\) and \(M\), the finite moment \(\int \log \htfn \, d\rho < \infty\) implies finite shell entropy (comparing against probabilities proportional to \(2^{-s}\)) and integrable within-shell entropy, so \(H_\rho(\mathcal{D}) < \infty\). Moreover, whenever two points share the same \(\mathcal{D}\)-itinerary at all times \(v \in \{-j, \ldots, j\}\), the small relative lift at each time is unique and its forward/backward conjugate by \(a^{\pm 1}\) remains inside the uniqueness radius at the adjacent time. Thus all consecutive relative lifts agree, giving representatives \(g\) and \(gu\) such that
\begin{equation}\label{eq:two-sided-atom}
  a^{-v} u a^v \text{ lies in a fixed small ball about } I \qquad (|v| \le j).
\end{equation}

Equation \eqref{eq:two-sided-atom} forces \(|u_{il}| \ll e^{-j|x_i - x_l|}\) for all \(i \ne l\), while the diagonal entries lie in a compact positive interval and can be adjusted by \(O(e^{-\gamma j})\) to have product \(1\) via \(\det u = 1\). Thus for every initial point \(g\), the two-sided atom \(\mathcal{D}_{-j}^j(\pi g)\) lies inside the image of a diagonal tube of width \(O_g(e^{-\gamma j})\) as in Proposition~\ref{prop:diag-tubes}. Setting \(P = \exp(\gamma j / (2B))\) gives \(\rho(\mathcal{D}_{-j}^j(\pi g)) \ll_g (1+j) e^{-\gamma j / (2B)}\) for large \(j\). For every \(a\)-invariant set of positive mass this bound persists under normalized restriction, up to a constant. Integrating the negative logarithm divided by \(2j+1\) and applying Fatou gives, by stationarity, the usual entropy limit of consecutive names, at least \(\gamma/(4B)\). Thus almost every \(a\)-component has at least this partition entropy, by restricting to the union of any components below it. Here and below we use entropy decomposition and the ergodic Shannon--McMillan--Breiman theorem (Chaika--Weiss, \emph{Forum Math. Pi} \textbf{12} (2024), e7, Proposition~9.6(1)--(2), p.~21); decomposition extends from finite coarsenings by the vanishing entropy of the omitted tail. Uniqueness of decomposition, first under \(A\) and then under \(a\), gives positive \(a\)-entropy on almost every \(A\)-component.

Projection to full level preserves the entropy rate: each base trajectory has boundedly many lifts. Almost every projected \(A\)-component is ergodic for the full Cartan action and has positive entropy for \(a\). Inversion changes right to left action and reverses time, preserving entropy. Hence \cite[Theorem~1.3, p.~515]{EKL} gives a homogeneous probability. Its proof (\S6, pp.~543--545) gives an integral lattice in the conjugated derived group and excludes isolated coordinates by recurrence. The proof of Corollary~1.4 (p.~545) identifies equal blocks up to permutation, also in composite degree.

For a proper orbit represented by \(g\), the derived group is thus a product of equal special linear blocks of size \(d\ge2\). Its conjugate by \(g\) has the same commutant as its integral lattice by Borel density (D.~Witte Morris, \emph{Introduction to Arithmetic Groups}, 2015, Theorem~4.5.1(1), p.~56, applied to conjugation; there are no compact factors). This is the conjugate of the block scalars. Commutation with integral matrices is a rational linear system, so rational points are dense in its solution space. Avoiding the finitely many equal-eigenvalue hyperplanes gives \eqref{eq:rational-b}.

Each rational \(b\) admits finitely many coordinate assignments, each specifying one coset of its block centralizer. The finite cover contributes finitely many integral translates with conjugate rational matrices. Proposition~\ref{prop:equal-block} makes this countable union \(\rho\)-null, so the projection is Haar. Hence \(\rho\ll m_{X_0}\), since the finite smooth cover sends null sets to null sets. Its invariant density is constant by Mautner (Witte Morris, Corollary~11.2.8, p.~218): the square root is an \(A\)-fixed unitary vector, and no proper closed normal subgroup of \(G\) contains a cocompact subgroup of \(A\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rigidity}]
For any weak-\(*\) limit \(\mu\) of the measures in Theorem~\ref{thm:cusp}, we proved \(\mu(X) = 1\) in Section~\ref{sec:prime-sum}. Integrating \eqref{eq:cusp-tail} gives \(\int \log \htfn \, d\mu < \infty\), and the Portmanteau theorem transfers the open-set return inequality \eqref{eq:return-bound} to \(\mu\) (pulling back to \(X_0\) first). If \(\mu\) is \(A\)-invariant on \(X\), its uniform finite-fiber lift to \(X_0\) (obtained in the limit by testing against continuous fiber averages) is also \(A\)-invariant and obeys \eqref{eq:cusp-tail} and \eqref{eq:return-bound}. Theorem~\ref{thm:abstract-rigidity} yields \(\mu = m_{X_0}\) upstairs, hence \(\mu = m_X\) downstairs. On the finite quotient \(X/Z_K(A)\), averaging over the finite right action of \(Z_K(A)\) yields a uniform lift whose prelimit is a convex combination of squared moduli of right-translated unit Hecke vectors; because right translation by \(Z_K(A)\) preserves height and commutes with \(A\), both \eqref{eq:cusp-tail} and \eqref{eq:return-bound} persist by linearity, again forcing Haar probability.

It remains to verify the noncompact entropy identity \eqref{eq:entropy-id} for every \(x \in \mathbb{R}^n\) with \(\sum_{i=1}^n x_i = 0\), including singular directions. For Haar probability \(m_X\), reduction in a Siegel set \eqref{eq:siegel-coords} gives \(\ell_1 \asymp_n a_n\) (from the first nonzero coordinate of an integral row) and \(-\log a_n = \sum_{s=1}^{n-1} (s/n)\log \alpha_s\). Since \(s(n-s) - \beta s/n > 0\) for every \(0 < \beta < n\), we have \(\int_X \htfn^\beta \, dm_X < \infty\), so the shell partition \(\mathcal{D}\) has finite \(m_X\)-entropy. Applying the same construction to \(a_x\) gives off-diagonal entry bounds \(O(e^{-j|x_i - x_l|})\) in \eqref{eq:two-sided-atom}, allowing equal coordinates. In the local chart of all matrix entries except one diagonal entry solved by \(\det = 1\), Haar density is bounded, so each two-sided atom has volume at most \(C e^{-2j D(x)}\) (projection only shrinks volume up to normalization). Integrating the information as above gives \(h_{m_X}(R_{a_x}) \ge D(x)\).

For the converse upper bound over \emph{all} \((R_{a_x})\)-invariant probabilities \(\nu\) (without requiring trajectories to remain in a compact set or invoking a compact Ruelle inequality), fix a compact set \(\mathcal{K} \subset X\) and \(\epsilon > 0\). Lifting \(\mathcal{K}\) to a compact set of representatives in \(G\), a small exponential box about \(I\) of diagonal widths \(c\epsilon\) and \((i,l)\)-entry widths \(c\epsilon e^{-j(x_l - x_i)_+}\) remains within \(\epsilon/3\) of \(I\) under all forward conjugations \(a_x^{-v}(\cdot)a_x^v\) (\(0 \le v \le j\)) and has Haar volume \(\gg_\epsilon e^{-j D(x)}\). Placing disjoint translates of these boxes at a maximal \(\epsilon\)-separated family in the forward length-\(j\) orbit metric and comparing against the bounded volume of a compact enlargement shows that \(\mathcal{K}\) can be covered by \(O_{\epsilon,\mathcal{K}}(e^{j D(x)})\) balls of radius \(\epsilon\) in the length-\(j\) orbit metric (with no injectivity assumption on long orbits). Now let \(\nu\) be any ergodic \((R_{a_x})\)-invariant probability, let \(\mathcal{F}\) be any finite measurable partition with \(b\) atoms, and choose compact cores inside the atoms leaving complement mass \(< \tau\). Distinct cores have positive separation. By the ergodic theorem and Shannon--McMillan--Breiman, on a subset of positive measure inside a fixed compact \(\mathcal{K}\), for all sufficiently large \(j\) trajectories spend at most \(2\tau j\) steps outside the cores and every length-\(j\) name has \(\nu\)-measure at most \(\exp[-j(h_\nu(R_{a_x},\mathcal{F}) - \tau)]\). Any ball of sufficiently small radius in the orbit metric contains names differing from a single reference name at at most \(4\tau j\) positions, so it covers at most \(\sum_{v \le 4\tau j} \binom{j}{v} b^v\) such names---a count whose exponential growth rate vanishes as \(\tau \downarrow 0\). Comparing against the \(O(e^{j D(x)})\) covering bound and letting \(\tau \downarrow 0\) gives \(h_\nu(R_{a_x}, \mathcal{F}) \le D(x)\). Taking the supremum over \(\mathcal{F}\) and applying ergodic decomposition proves \eqref{eq:entropy-id} for all invariant probabilities. Finite quotients preserving the dynamics retain the same entropies by the finite-fiber argument, completing the proof of Theorem~\ref{thm:rigidity}.
\end{proof}

\section{A quantitative differential lift for spherical forms}\label{sec:lift}

A right \(K\)-invariant Hecke--Maass cusp form satisfies the return tests, but these give no control of the Cartan derivatives of its measure. We construct a differential lift whose symbol concentrates near one point of the compact orbit. Its degree must grow fast enough to offset the loss from separating nearby roots, yet slowly enough to preserve the mass distribution on the base up to a small error.

We identify the dual of \(\mathfrak{g} = \mathfrak{sl}_n(\mathbb{R})\) with trace-zero real matrices by \(\xi(Z) = \tr(\xi Z)\). Write \(R_Z\) for right differentiation along \(g\exp(tZ)\) and put \mbox{\(D_Z = -i T^{-1} R_Z\)}. Fix a Frobenius orthonormal basis of \(\mathfrak{g}\) consisting of symmetric and skew-symmetric matrices. For a polynomial \(P\) in the coordinates \(\xi(Z)\), let \(D(P)\) denote its Weyl-symmetrized quantization, obtained by averaging over all orderings of the factors \(D_Z\). The invariant power sums \(P_s(\xi) = \tr(\xi^s)\) (\(2 \le s \le n\)) produce central differential operators \(D(P_s)\) by differentiated \(\mathrm{Ad}\)-invariance. Let \(f \in L^2_{\mathrm{cusp}}(X)\) be a unit right \(K\)-invariant joint eigenfunction satisfying
\begin{equation}\label{eq:central-ops}
  D(P_s) f = e_s f \quad (2 \le s \le n), \qquad e_1 = 0, \qquad e_2 = 1, \qquad
  T^2 f = \Biggl(-\sum_{Z\text{ sym}} R_Z^2 + \sum_{Z\text{ skew}} R_Z^2\Biggr) f.
\end{equation}
Here \(e_s\) denotes the power-sum eigenvalue (distinct from the elementary symmetric functions of Section~\ref{sec:shifts}), which is real by formal self-adjointness and the energy estimates below. Using Newton's identities on the power sums \(e_1, \ldots, e_n\) yields a monic degree-\(n\) characteristic polynomial. As in Theorem~\ref{thm:spherical}, assume its roots are real with minimum separation \(\Delta_T \ge \kappa J^{-1/(16(n-1))}\) for \(J = \lfloor \log_2 T \rfloor \ge 2\), and list them in decreasing order as the entries of the trace-zero diagonal matrix \(\lambda\) (so \(\|\lambda\|_F = 1\)).

Regular limiting infinitesimal characters give a uniform gap. By the filtered Harish-Chandra projection (P.~Etingof, \emph{Representations of Lie Groups}, MIT 18.757, Lecture~14, Theorem~14.1(iv), p.~76), the top homogeneous parts of the central eigenvalue polynomials are the restrictions of \(P_s\) to the diagonal, with \(-i\) multiplying the spectral parameter (the \(\rho\)-shift affects only lower-degree terms). For the unitary spherical parameter with induction exponent \(\nu+\rho\), one has \(\Re\nu\in\operatorname{conv}(W\rho)\), with \(\rho\) half the positive root sum; see \cite[\S2.2, Theorem~2.7(3), arXiv pp.~12--13]{SV1}. Consequently, for any sequence of spherical cusp forms whose normalized infinitesimal-character limit points are regular, the imaginary part dominates as \(T \to \infty\), the scaling by \(T\) is comparable to the spectral-parameter norm via the quadratic symbol, and the normalized Newton polynomials converge along subsequences to real polynomials with distinct real roots. Real coefficients and simplicity of the limiting roots therefore guarantee both reality and uniform separation \(\Delta_T \ge \kappa > 0\) for all sufficiently large \(T\).

In the next lemma the letters are taken in the fixed orthonormal basis, and words act on \(f\). Coefficient bounds for the auxiliary polynomials are fixed in terms of \(n\); for a general bound \(C\) the implied constant may also depend on \(C\).

\begin{lemma}[Factorial derivative bounds and growing-degree quantization]\label{lem:diff-lift}
Let \(f\) be a unit \(K\)-spherical cusp form satisfying \eqref{eq:central-ops} with \(T \ge 1\).
\begin{enumerate}
  \item Every ordered word of length \(r\) in the scaled derivatives \(D_Z\) has \(L^2\)-norm at most \(C_n^r r!\).
  \item Set
  \[
    q_j(\xi) = \left(\frac{1 + \tr(\xi\lambda)}{2}\right)^j, \qquad
    v_j = D(q_j) f, \qquad
    c_j = \int_K q_j(k \lambda k^{-1})^2 \, dk.
  \]
  If \(Q\) is \(q_j\) or a product of \(q_j\) with a polynomial of fixed bounded degree (at most \(n\)) and bounded coefficients, and \(V f\) is its ordered quantization (also allowing products of the respective ordered operators), then for every bounded right \(K\)-invariant function \(\phi \in C^1(X)\) with bounded first derivatives,
  \begin{equation}\label{eq:growing-degree}
    \begin{aligned}
      \int_X \phi |Vf|^2 \, dm_X
      &= \left(\int_K |Q(k\lambda k^{-1})|^2 \, dk\right) \int_X \phi |f|^2 \, dm_X \\
      &\quad + O_n\Bigl(T^{-1}\exp\bigl(C_n(j+1)\log(j+2)\bigr)\|\phi\|_{C^1}\Bigr).
    \end{aligned}
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For (1), the full positive elliptic operator \(\mathcal{D} = -\sum_Z R_Z^2\) equals the quadratic Casimir in \eqref{eq:central-ops} plus twice the nonnegative compact Casimir \(\Omega_K = -\sum_{Z\text{ skew}} R_Z^2\). The linear span of length-\(r\) right derivatives of \(f\) is a quotient of the \(r\)-fold tensor power of the finite-dimensional \(K\)-module \(\mathfrak{g}\). Because each infinitesimal action on a tensor power is a sum of \(r\) bounded terms (and one may pass to the orthogonal complement of the kernel before estimating eigenvalues), \(\Omega_K\) has operator norm at most \(C_n r^2\) on this span (and vanishes at \(r = 0\)). Inductively, for any smooth \(L^2\) word \(w\) of length \(r\), centrality of the quadratic Casimir and the finite-dimensional \(K\)-action ensure \(\mathcal{D}w \in L^2\). Testing against \(\chi^2 \overline{w}\) for exhausting distance cutoffs \(\chi\) whose gradient tends uniformly to zero in the complete left-invariant metric (justified via local Lipschitz approximation) gives
\[
  \|\chi \nabla w\|_2^2 \le 2 \|w\|_2 \|\mathcal{D}w\|_2 + 4 \||\nabla \chi| w\|_2^2,
\]
proving \(\nabla w \in L^2\) and, upon letting \(\chi \to 1\), the exact energy identity. Each successive scaled derivative therefore multiplies the \(L^2\)-norm by at most \((1 + C_n r^2/T^2)^{1/2}\), which establishes (1) and justifies all integrations by parts below.

In (2) we integrate by parts in \(\langle \phi V f, V f \rangle\) one derivative at a time. At the first derivative of \(\phi\) we stop: the factor \(T^{-1}\) and part (1) give the error by Cauchy--Schwarz using only first derivatives of \(\phi\). Reordering a remaining word of length \(r = O_n(j+1)\) takes at most \(r^2\) adjacent swaps. By telescoping, each error is \(T^{-1}\) times words of length \(r-1\) with bounded structure constants; we do not reorder the errors. Coefficient sums through degree \(r\) are at most \(C_n^{r+1}\) before invariant reduction.
Right \(K\)-invariance of \(\phi\) and \(f\) allows us to average the symbol over \(K\). Its restriction to symmetric matrices is a \(K\)-invariant polynomial. Since every such matrix can be diagonalized under \(K\), the diagonal restriction determines the polynomial on symmetric matrices. Determinant-correcting signs allow every permutation. Inclusion--exclusion on index coincidences expresses each symmetrized diagonal monomial in terms of the power sums \(P_1,\ldots,P_n\) and higher ones, using partitions of at most \(n\) positions. Cayley--Hamilton and Newton's identities reduce the higher powers by a fixed-order recurrence costing \(C_n^{O(r)}\) in coefficient norm. Projecting first to trace zero gives a polynomial in \(P_2,\ldots,P_n\) with coefficient sum \(\le \exp(C_n(r+1)\log(r+2))\).

Subtracting this polynomial from the \(K\)-average, with \(P_s\) now defined on \(\mathfrak{g}^*\), leaves only monomials containing a skew coordinate. Moving a skew derivative to the right kills the \(K\)-invariant \(f\) up to the same bracket errors. Reordering into central operators \(D(P_s)\) evaluates the invariant part at \(e_s = P_s(\lambda)\). The coefficient bounds and part (1) give \eqref{eq:growing-degree}, also for sums of varying degrees.
\end{proof}

On \(\{k \lambda k^{-1} : k \in K\}\) we have \(\frac{1 + \tr(\xi\lambda)}{2} = 1 - \frac{1}{4}\|\xi - \lambda\|_F^2\). Integration over a ball of radius \(c(j+1)^{-1/2}\) about \(I\) in \(K\) gives \(c_j \gg_n (j+1)^{-\dim K / 2}\) uniformly as \(\lambda\) approaches a wall. Outside \(\|\xi - \lambda\|_F \le j^{-1/4}\) the weight \(q_j(\xi)^2\) is \(O(e^{-c\sqrt{j}})\). We take \(j = \lfloor J^{3/4} \rfloor\) for large \(T\). At this degree the reordering cost is subpolynomial in the spectral parameter. The localization radius, on the other hand, is small enough to compensate for the loss from interpolation below.
For the lift \(v = v_j / \|v_j\|_2\), the normalizing factor is determined by \eqref{eq:growing-degree}, which gives \(\|v_j\|_2^2 = c_j + O_n(T^{-1+o(1)})\). Apply \eqref{eq:growing-degree} with \(\phi = 1\) to \((V - p_V(\lambda))D(q_j)\) for a scaled word \(V\) of length at most \(n\) and symbol \(p_V\). On the indicated neighborhood the symbol differs from its value at the center by at most a constant times the radius, and outside it the exponential decay absorbs the cost of normalization. This gives the first estimate below. Applying the same formula to the unnormalized lift and dividing by its squared norm evaluates \(\int \phi |v|^2 \, dm_X\). Thus
\begin{equation}\label{eq:lift-estimates}
  \begin{aligned}
    \|(V - p_V(\lambda)) v\|_2 &\ll_n J^{-3/16}, \\
    \left|\int_X \phi\bigl(|v|^2 - |f|^2\bigr)\, dm_X\right|
    &\ll_n J^{-3/16} \|\phi\|_{C^1}
    \qquad (\phi \text{ right } K\text{-invariant}).
  \end{aligned}
\end{equation}
Because \(v\) is obtained from \(f\) by right differentiation, \(v\) remains cuspidal and satisfies the same Hecke equations as \(f\); hence \(v\) obeys \eqref{eq:cusp-tail} and \eqref{eq:return-bound} uniformly.

\begin{proposition}[Quantitative Cartan defect]\label{prop:cartan-defect}
Let \(H_i = E_{ii} - E_{i+1,i+1}\) (\(1 \le i \le n-1\)) be the simple coroot basis of the diagonal Cartan algebra. Under the hypotheses of Theorem~\ref{thm:spherical}, for every compactly supported \(C^n\) function \(\psi\) on \(X\) (with \(\|\psi\|_{C^n}\) defined as the sum of suprema of right derivatives through order \(n\) in the rational basis of off-diagonal matrix units and \(H_i\), including order zero),
\begin{equation}\label{eq:cartan-defect}
  \left|\int_X (R_{H_i}\psi) |v|^2 \, dm_X\right|
  \le C_{n,\kappa} \|\psi\|_{C^n} J^{-1/8}.
\end{equation}
\end{proposition}

\begin{proof}
By centrality of \(D(P_s)\) and \eqref{eq:central-ops}, \(\langle [D(P_s), \psi] v, v \rangle = 0\) for \(2 \le s \le n\). Expand the commutator by the Leibniz rule and multiply by \(iT\). Every term placing two or more derivatives onto \(\psi\) contributes \(O_n(T^{-1}\|\psi\|_{C^n})\) by \eqref{eq:lift-estimates}. In the single-derivative terms, replacing the remaining scaled words acting on \(v\) by their symbols evaluated at \(\lambda\) incurs error \(O_n(J^{-3/16}\|\psi\|_{C^n})\) by \eqref{eq:lift-estimates}, and the leading sum equals differentiation in the trace-free diagonal direction \(s(\lambda^{s-1})_0\) (where subscript zero subtracts the scalar trace).

It is only in recovering the individual Cartan directions that we pay for a small gap. To express a simple coroot \(H_i\) in the basis \(\{s(\lambda^{s-1})_0 : 2 \le s \le n\}\), interpolate the diagonal entries of \(H_i\) at the \(n\) distinct roots \(\lambda_1,\ldots,\lambda_n\) by its Lagrange polynomial of degree at most \(n-1\). Because \(|\lambda_r| \le 1\) and each denominator is a product of \(n-1\) pairwise root differences, the sum of absolute coefficients of the interpolating polynomial is \(O_n(\Delta_T^{-(n-1)})\). Subtracting the trace kills the constant term, and dividing each coefficient of \(z^{s-1}\) by \(s\) represents \(H_i\) as a linear combination of \(s(\lambda^{s-1})_0\) with \(\ell^1\)-weight \(O_n(\Delta_T^{-(n-1)})\). Under the assumption \(\Delta_T \ge \kappa J^{-1/(16(n-1))}\), this multiplier is \(O_{n,\kappa}(J^{1/16})\), giving net error \(O_{n,\kappa}(J^{1/16} J^{-3/16}) = O_{n,\kappa}(J^{-1/8})\) and proving \eqref{eq:cartan-defect}.
\end{proof}

Thus \eqref{eq:cartan-defect} implies \(A\)-invariance of all weak-\(*\) limits of \(|v|^2 m_X\); combined with Theorems~\ref{thm:cusp} and~\ref{thm:rigidity} and \eqref{eq:lift-estimates}, this yields qualitative spherical arithmetic quantum unique ergodicity under the stated spectral condition (averaging a general bounded \(C^1\) test \(\psi\) over \(K\) on the right preserves \(\|\psi\|_{C^1}\) up to \(O_n(1)\)). Passing to a limit in this way loses the size of the defect.

\section{An algorithmic rate via finite real-algebraic optimization}\label{sec:tarski}

The return and height bounds contain constants we do not know numerically. We could absorb them by scaling down a probability measure, but would then have to compare it with an unknown multiple of Haar measure. Instead we allow two measures of the same unknown mass and maximize the difference of their integrals against a common test function. If the mass tends to zero this difference vanishes. Otherwise rigidity forces the same multiple of Haar measure on both sides in the limit, and the two contributions cancel.

The integer input is \(J=\lfloor\log_2 T\rfloor\). We use real quantifier elimination and decision in the form of \cite[RAND text, \S2, Theorems~31 and~37, pp.~39, 42]{Tarski}, representing algebraic constants by polynomial equations and rational isolating intervals.

We work on \(X_0 = \Gamma_0 \backslash G\) at principal level \(M \ge 3\) (taking the exceptional prime set empty in the notation \(R_{n,M}\), or omitting any fixed exceptional set from the prime dictionary and recording it as a parameter). Let \(\eta = \eta_n\) be the determinant-one exponent \eqref{eq:eta-def}. For each integer \(s \ge 2\), we impose three finite families of constraints:
\begin{enumerate}
  \item \emph{Return tests:} For every nonempty subset \(\mathcal{P}\) of available primes \(p \le s\) (\(p \equiv 1 \pmod M\)) and every union \(W\) of at most \(s\) open rational boxes in \(G\) whose endpoints have numerators in \([-s, s]\) and denominators in \([1, s]\), include the indicator \(\mathbf{1}_{\pi W}\) with upper bound \(\mathcal{B}(W,\mathcal{P})\).
  \item \emph{Height tail tests:} For every integer \(1 \le h \le s\), include the indicator \(\mathbf{1}_{\htfn > h}\) with upper bound \(h^{-\eta}\).
  \item \emph{Cartan derivative tests:} For every integer \(1 \le b \le s\) and every polynomial \(P\) in the \(n^2\) matrix entries of total degree at most \(s\) with rational coefficients of numerators in \([-s, s]\) and denominators in \([1, s]\), form the compactly supported \(C^{n+1}\) periodization
  \[
    \phi(\pi g) = \sum_{\gamma \in \Gamma_0}
    P(\gamma g)\left(1 - \frac{\|\gamma g\|_F^2}{b^2}\right)_+^{n+2}.
  \]
  For each \(1 \le i \le n-1\), include \(R_{H_i}\phi\) with two-sided absolute bound \(A_\phi(s^{-1/8} + s^{-\eta})\), where \(A_\phi = 1 + \lceil \|\phi\|_{C^n} \rceil\).
\end{enumerate}

Every datum above is effectively semialgebraic. Since \(\phi\) and its derivatives vanish unless some translate \(\gamma g\) satisfies \(\|\gamma g\|_F \le b\), we may compute \(\|\phi\|_{C^n}\) by semialgebraic optimization over \(\|g\|_F \le b\). Cofactor bounds restrict the contributing \(\gamma \in \Gamma_0\) to an explicit finite list, so Tarski elimination determines \(A_\phi\).
The union over \(s \ge 2\) of the functions \(\phi\) in family~(3) is dense in \(C_c^1(X_0)\) with supports in a common compact set for each target: lifting a smooth compactly supported test via a finite partition of unity on covering charts, extending smoothly to ambient matrices near the support, dividing by a strictly positive interior bump \((1 - \|g\|_F^2/b^2)_+^{n+2}\), and applying Bernstein approximation in \(C^1\) on a cube containing the ball gives the claim after multiplication and periodization. Indeed each differentiated Bernstein average uses scaled forward differences, uniformly close to the derivative on the mesh by uniform continuity. The variance bound gives uniform concentration of the binomial weights. We round coefficients to rationals only after fixing the degree.

To bound representatives explicitly, enumerate integral matrices in \(\mathrm{SL}_n(\mathbb{Z})\) by increasing max-entry norm (breaking ties lexicographically) to obtain a finite lift set \(\Delta\) for \(\mathrm{SL}_n(\mathbb{Z}/M\mathbb{Z})\) (finite by surjectivity in Section~\ref{sec:correspondences}), and set
\[
  B_s = (10n)^{10 n^2} \Bigl(1 + \max_{\delta \in \Delta} \|\delta\|_F^2\Bigr) s^n.
\]
By reduced-basis bounds in Section~\ref{sec:marked-gaps} (\(d_i \ge (\sqrt{3}/2)^{i-1}/s\) with \(\prod d_i = 1\) and orthogonal coefficients bounded by \(1/2\)) followed by multiplication by a lift in \(\Delta\), every point of \(X_0\) with \(\htfn \le s\) admits a representative \(g \in G\) satisfying \(\|g\|_F \le B_s\). On \(\|g\|_F \le B_s\), box membership, height testing (testing \(\|zg\| < 1/h\) only over integer rows with \(\|z\| \le \|g^{-1}\|_{\mathrm{op}}/h\), bounded via cofactors), and periodized sums are all finite real-algebraic conditions.

We compare two arrays on a single test function by imposing a Lipschitz condition across their combined support.

Let \(d_s\) be the total number of tests in families~(1)--(3) (counting repetitions). Consider all pairs of discrete atomic arrays, each consisting of at most \(d_s + 3\) atoms with positions \(g_\alpha \in G\) (\(\|g_\alpha\|_F \le B_s\), \(\htfn(g_\alpha) \le s\)), nonnegative weights \(w_\alpha \ge 0\), and values \(z_\alpha \in [-1, 1]\), together with a single common mass parameter \(t \in [0, 1]\), subject to:
\begin{itemize}
  \item Each array has total mass \(\sum_\alpha w_\alpha \in [t - s^{-\eta},\, t]\), and for every test in families~(1)--(3) its weighted sum obeys the prescribed bound plus additive slack \(1/s\) (taking absolute value only for family~(3)).
  \item Across all pairs \((\alpha,\beta)\) in the combined list of atoms from both arrays,
  \begin{equation}\label{eq:lipschitz-atoms}
    |z_\alpha - z_\beta| \le \|g_\alpha^{-1} \gamma g_\beta - I\|_F
    \qquad (\gamma \in \Gamma_0).
  \end{equation}
  Since \(|z_\alpha - z_\beta| \le 2\), only matrices \(\gamma \in \Gamma_0\) with \(\|g_\alpha^{-1}\gamma g_\beta - I\|_F \le 2\) need checking; by cofactor bounds, every such \(\gamma\) satisfies \(\|\gamma\|_F \le \lceil B_s(2 + \sqrt{n}) n! (1 + B_s)^n \rceil\), restricting \eqref{eq:lipschitz-atoms} to an explicit finite set of matrices.
\end{itemize}
Let \(d(s) \in [0, 2]\) be the supremum of \(\bigl|\sum_{\text{array 1}} w_\alpha z_\alpha - \sum_{\text{array 2}} w_\beta z_\beta\bigr|\) over feasible arrays and \(a(s)\) the least multiple of \(1/s\) in \([0, 2]\) bounding the objective. Computing \(a(s)\) takes at most \(2s + 1\) Tarski decisions after enumerating the tests. Put
\begin{equation}\label{eq:R-def}
  R_{n,M}(T) = \min\Bigl(\{4\} \cup \bigl\{a(s) + 2 s^{-\eta} + 2/s + s^{-1/8} : 2 \le s \le \lfloor \log_2 T \rfloor\bigr\}\Bigr),
\end{equation}
with the singleton \(\{4\}\) if \(\lfloor \log_2 T \rfloor < 2\). The minimum decreases weakly with the supplied integer \(J\). No real-number oracle is needed at dyadic endpoints. The value is computable and algebraic; it does not determine the multiplier in \eqref{eq:quant-que}.

\begin{proof}[Proof of Theorem~\ref{thm:spherical}]
The finite comparison gives \eqref{eq:quant-que} by approximation of the two measures. The converse passage, from arbitrary feasible arrays to limiting measures, will give \(R_{n,M}(T) \to 0\).

\emph{Domination.} The measures to be compared are \(\nu_1 = |v|^2 m_{X_0}\) (where \(v\) is the normalized differential lift of Section~\ref{sec:lift}) and \(\nu_2 = m_{X_0}\). Both measures satisfy families~(1) and~(2) up to a single uniform constant independent of \(T\) and \(s\): for \(\nu_1\) by Proposition~\ref{prop:return-test} and Theorem~\ref{thm:cusp}; for \(\nu_2\) because the constant function \(1\) is a joint Hecke eigenfunction and \eqref{eq:siegel-coords} gives at least the tail exponent \(\eta_n\) (indeed any \(\beta < n\)). Both satisfy family~(3) up to a uniform constant depending only on \((n,\kappa)\) by Proposition~\ref{prop:cartan-defect} (for \(s \le J = \lfloor \log_2 T \rfloor\), \(J^{-1/8} \le s^{-1/8}\)) and exact \(A\)-invariance of Haar. We may therefore choose \(t \in (0, 1]\), independent of \(T, s\) and \(f\), so small that the scaled measures \(t\nu_1\) and \(t\nu_2\) satisfy families~(1)--(2) with constant \(1\) and family~(3) with just \(A_\phi s^{-1/8}\), reserving \(A_\phi s^{-\eta}\) for truncation.

For \(2\le s\le J\), restrict each \(t\nu_i\) to \(\{\htfn\le s\}\), losing mass at most \(s^{-\eta}\). Positive indicator integrals only decrease; each derivative integral changes by at most \(A_\phi s^{-\eta}\), already reserved in family~(3). For a nonzero bounded real \(C^1\) test put \(\tilde\psi=\psi/(C_n\|\psi\|_{C^1})\). The local matrix logarithm and the supremum bound away from \(I\) give \eqref{eq:lipschitz-atoms} and \(|\tilde\psi|\le1\).

If the retained mass is \(m>0\), first divide the restriction by \(m\). Its \(d_s\) statistics and its integral of \(\tilde\psi\) now lie in the closed convex hull of the joint value vectors, by separation. Approximate this vector within \(1/s\) in sup norm by a finite convex combination. Whenever the points are affinely dependent, vary their positive weights along a dependence, preserving mean and sum, until one vanishes. This leaves at most \(d_s+2\) atoms after repetition. Multiply the weights back by \(m\): the mass is exact and the approximation costs at most \(m/s\le1/s\) per coordinate, independently of truncation. For zero mass use no atoms. Taking the actual values of \(\tilde\psi\) on both arrays gives a feasible configuration. Consequently,
\[
  t\left|\int_{X_0} \tilde{\psi}\bigl(|v|^2 - 1\bigr)\, dm_{X_0}\right|
  \le a(s) + \frac{2}{s} + 2 s^{-\eta}.
\]
For the original spherical cusp form \(f\), replace \(\psi\) by its right \(K\)-average (preserving \(\|\psi\|_{C^1}\) up to \(O_n(1)\)) and apply \eqref{eq:lift-estimates} with \(J^{-3/16} \le s^{-1/8}\) to obtain a discrepancy bound proportional to \(a(s) + 2 s^{-\eta} + 2/s + s^{-1/8}\). Taking the minimum over \(2 \le s \le J\) proves \eqref{eq:quant-que} for large \(T\); enlarging \(C_{n,M,\kappa}\) covers bounded \(T\), complex tests split into real and imaginary parts, and isometric pullback recovers the original congruence level.

\emph{Decay.} Suppose for contradiction that \(d(s) \not\to 0\). There is then a subsequence \(s \to \infty\) with feasible configurations achieving objectives bounded below by \(\epsilon_0 > 0\). Since the objective is at most \(2t\), extracting a further subsequence gives \(t_s \to t_* > 0\). Because the second family imposes \(\rho_s(\htfn > h) \le h^{-\eta} + 1/s\) for every fixed integer \(h \ge 1\) once \(s \ge h\), both sequences of atomic measures are tight.

Passing to a subsequence gives weak-\(*\) limits \(\mu_1, \mu_2\) on \(X_0\), each of total mass \(t_*\). Every fixed rational-box union in family~(1) and every height set \(\{\htfn > h\}\) in family~(2) is open and occurs among the tests for all large indices. Portmanteau therefore transfers the return and tail bounds to \(\mu_1, \mu_2\), giving in particular finite logarithmic height moments. For each fixed periodized test \(\phi\) in family~(3), continuity gives \(\int R_{H_i}\phi \, d\mu_r = 0\). By the \(C^1\)-density proved above, \(\int R_{H_i}\psi \, d\mu_r = 0\) for all \(\psi \in C_c^\infty(X_0)\). Integration along translates shows that \(\mu_1, \mu_2\) are \(A\)-invariant. After division by \(t_* > 0\), both probabilities \(t_*^{-1}\mu_1\) and \(t_*^{-1}\mu_2\) satisfy Theorem~\ref{thm:abstract-rigidity} with multiplier \(1/t_*\). Hence \(\mu_1 = \mu_2 = t_* m_{X_0}\).

Equality of the limits does not yet suffice, since the values \(z_\alpha\) vary with \(s\). But \eqref{eq:lipschitz-atoms} implies a uniform Lipschitz bound in quotient distance on the combined finite support of both arrays (lifting a short geodesic from \(g_\alpha\) makes \(g_\alpha^{-1}\gamma g_\beta\) lie within a constant times path length of \(I\), while the range bound \([-1,1]\) controls large distances). Extend the values to \(X_0\) by the standard Lipschitz extension \(F_s(y) = \min\bigl(1, \max(-1, \inf_\alpha (z_\alpha + C\,\dist(y, \pi g_\alpha)))\bigr)\). By Arzel\`a--Ascoli, pass to a subsequence where \(F_s\) converges uniformly on compact subsets of \(X_0\) to a continuous bounded function \(F\). Together with tightness and \(\mu_1 = \mu_2\), this forces the objectives \(\bigl|\int F_s \, d\rho_{1,s} - \int F_s \, d\rho_{2,s}\bigr|\) to converge to \(0\), contradicting the lower bound \(\epsilon_0 > 0\). Hence \(d(s) \to 0\), \(a(s) \le d(s) + 1/s \to 0\), and therefore \(R_{n,M}(T) \to 0\).
\end{proof}

\begin{remark}[Defect formulation for frame vectors]
For a unit cuspidal joint Hecke vector the same argument proves \eqref{eq:quant-que} on the frame bundle whenever \(v \in L^2_{\mathrm{cusp}}(X)\) satisfies \eqref{eq:cartan-defect} at integer \(J \ge 2\). Use \(R_{n,M}(2^J)\) with a constant depending on the defect multiplier, taking \(\nu_1 = |v|^2 m_{X_0}\) and omitting \eqref{eq:lift-estimates} and \(K\)-averaging. Since \(R_{n,M}(T)\) is computable and tends to zero, a target \(\varepsilon > 0\) for \(R_{n,M}(T)\) is reached by testing \(s = 2, 3, \ldots\) until the bound falls below \(\varepsilon\). No prior bound on the first such \(s\) is needed. Classification supplies neither a cost estimate nor a logarithmic or polynomial order for \(R_{n,M}(T)\).
\end{remark}

\section{Obstructions and finite checks}\label{sec:obstructions}

The elementary correspondences do not move height in one direction, and the scalar recurrence alone admits escaping vectors. We exhibit these two obstructions and explain the limitation of a half-entropy estimate on a balanced cut. None gives an automorphic counterexample.

\subsection{Failure of one-way elementary height shifts}

In the upper-triangular Siegel coordinates \eqref{eq:siegel-coords}, the diagonal exponent lists of upper-triangular representatives for an elementary index-\(p^s\) sublattice (after determinant normalization) include all Weyl translates
\[
  v_a = \mathbf{1}_{a \in I} - \frac{s}{n}, \qquad |I| = s,
\]
already realized by diagonal sublattices. On a diagonal input sufficiently deep in a Siegel chamber (so no reduction crossing occurs), the coordinate shifts are
\[
  \Delta \log_p \alpha_j = \mathbf{1}_{j \in I} - \mathbf{1}_{j+1 \in I}, \qquad
  \Delta \log_p y_j = |I \cap [1,j]| - \frac{js}{n}.
\]
Both signs occur for every \(1 \le j, s < n\), as illustrated for \(n = 3, s = 1\) in Table~\ref{tab:sl3-shifts}. For a bottom rank-\(k\) mark with \(m = n - k\), the parabolic height shift is \((i/m - j/k)\log p\) with \(p^{(m-i)j}\) lifts, all incorporated in \eqref{eq:Ts-transport}. Consequently, an elementary Hecke operator cannot be replaced by a one-way scalar height shift.

\begin{table}[ht]
\centering
\caption{Elementary height shifts for \(n = 3\), \(s = 1\) in Siegel coordinates \eqref{eq:siegel-coords}.}
\label{tab:sl3-shifts}
\begin{tabular}{@{}ccccc@{}}
\toprule
Position of \(p\) & \(\Delta\log_p\alpha_1\) & \(\Delta\log_p\alpha_2\) & \(\Delta\log_p y_1\) & \(\Delta\log_p y_2\) \\
\midrule
\(1\) & \(1\) & \(0\) & \(2/3\) & \(1/3\) \\
\(2\) & \(-1\) & \(1\) & \(-1/3\) & \(1/3\) \\
\(3\) & \(0\) & \(-1\) & \(-1/3\) & \(-2/3\) \\
\bottomrule
\end{tabular}
\end{table}

Similarly, the torus Poincar\'e bound \eqref{eq:torus-poincare} alone yields only \(\min(1, C \|\nabla f\|_2^2 U^{-2})\). For spherical forms with \(\|\nabla f\|_2 = T\), this bound permits a point mass at height \(U = T/2\), which explains why Sections~\ref{sec:localization}\,--\,\ref{sec:prime-sum} must eliminate the temporary Sobolev parameter \(L\) completely.

\subsection{A sharp scalar recurrence obstruction}

The annihilator \eqref{eq:Lp-annihilator} for \(L_p\) alone, even combined with the exact shift rules and cross-prime commutations \eqref{eq:LpZ-Qpi}, does \emph{not} imply uniform cusp non-escape without an independent bound such as Lemma~\ref{lem:satake-exclusion}. Fix a cut \(k\), put \(q = n/\gcd(n,k) \ge 2\), and let \(\mathcal{H}\) have orthonormal basis \(\{e_{t,m} : t,m \in \mathbb{Z}_{\ge 1}\}\) with height coordinate \(x(t,m) = t - \log m\). Define \(Z_p e_{t,m} = e_{t,pm}\), \(L_p = Z_p^*\), and \(Q_{p,j} = \mathbf{1}_{p^j \mid m}\). All identities in \eqref{eq:LpZ-Qpi} hold, including cross-prime commutations, and the infinite-divisibility subspace is zero. Taking formal Satake parameters \(p^{-\theta}, p^\theta, 1, \ldots, 1\) (of product \(1\) and reciprocal-conjugate symmetric), a \(k\)-subset may select \(p^{-\theta}\) while omitting \(p^\theta\), so \eqref{eq:Lp-annihilator} contains the factor \(L_p^q - p^{-q\theta}\).

Whenever \(2 q \theta > 1\), the normalized vectors
\[
  u_t = \left(\sum_{a \ge 1} a^{-2 q \theta}\right)^{-1/2}
        \sum_{a \ge 1} a^{-q\theta} e_{t, a^q}
\]
satisfy \(L_p^q u_t = p^{-q\theta} u_t\) identically for every prime \(p\) (hence obey \eqref{eq:Lp-annihilator} at every prime). Each individual \(u_t\) has bounded upper height, yet for every fixed \(R\) its squared mass in \(\{x > R\}\) tends to \(1\) as \(t \to \infty\). The threshold \(2q\theta = 1\) is sharp for this scalar model; in particular \(\theta = 1/3\) already breaches it at both cuts of \(n = 3\) (where \(q = 3\)). Even without determinant-one phases (\(q = 1\)), for \(2 \le k \le n-2\) two copies of \(\{p^{-1/3}, p^{1/3}\}\) produce a root \(p^{-2/3}\) satisfying \(2\theta > 1\). Our proof goes beyond this scalar relation by combining the signed boundary inequality (Proposition~\ref{prop:signed-boundary}), the joint backward Levi recurrences \eqref{eq:triangular-elim}--\eqref{eq:monic-XY}, and band separation in Lemma~\ref{lem:satake-exclusion} in both blocks.

\subsection{Balanced equal-block entropy and quantitative scope}

A proper standard parabolic subgroup is non-unimodular and cannot carry a finite homogeneous invariant measure, but reductive Levi subgroups can. For a coordinate Levi with block sizes \(b_i'\) and a two-level diagonal vector with \(j\) higher coordinates distributed as \(t_i\) per block, the ambient and internal positive-root sums are \(D = j(n-j)\) and \(D_H = \sum_i t_i(b_i' - t_i)\), satisfying \(D_H \le (\max_i b_i' / n) D\) by concavity (extending to arbitrary \(x\) by slicing between ordered coordinate values). For two blocks of size \(n/2\), one high coordinate in each gives \(D_H=D/2\). Thus a half bound for this cut alone cannot exclude the blocks. With just one high coordinate in total, however, \(D_H=n/2-1 < (n-1)/2=D/2\); equality is not simultaneous. The rigidity proof uses Proposition~\ref{prop:equal-block}, not this comparison.

The cusp tail \eqref{eq:cusp-tail} and the tube bounds \eqref{eq:diag-tube} are spectral-parameter-independent power estimates, and \eqref{eq:cartan-defect} gives a logarithmic Cartan defect \(J^{-1/8}\) on the differential lift \(v\). Vandermonde interpolation loses rank at repeated roots, so \eqref{eq:cartan-defect} does not cover arbitrary singular spectral sequences. By contrast, the proof that \(a(s) \to 0\) in Section~\ref{sec:tarski} passes through qualitative measure classification \cite{EKL} and does not produce a polynomial bound \(a(s) \le C s^{-c}\) (which would yield a logarithmic discrepancy rate for \eqref{eq:quant-que}).

\subsection{Scope of the finite verification script}

The exact integer and rational checks in \texttt{verify.py} require only the standard library of Python 3.9 or later. Run
\[
  \texttt{OMP\_NUM\_THREADS=1 python3 -I -B -W error verify.py}
\]
The script performs no file, subprocess or network I/O. It checks the signed triangular inversion and the rank counts \eqref{eq:rank-count} for \(p \in \{2,3,5,11\}\) and \(1 \le a \le 9\) (3,320 coefficients), enumerating binary subspaces independently in reduced row echelon form for \(1 \le d \le 6\). Further checks concern the Weyl shifts, branch counts \eqref{eq:Ts-transport}, entropy cuts, cyclic identities \eqref{eq:cyclic-gf}--\eqref{eq:Aph-adjoint}, return exponents \eqref{eq:block-exponents}, phase bounds \eqref{eq:two-ended-bound}, interpolation and tail margins for \(3 \le n \le 10\). The cyclic and phase checks use selected data. Three model polynomials test the weight transport of Section~\ref{sec:prime-sum}, including infinite divisibility. These finite calculations neither evaluate \(R_{n,M}(T)\) by quantifier elimination nor verify the analytic or ergodic arguments of Sections~\ref{sec:statements}\,--\,\ref{sec:tarski}.

\section*{Author contributions and use of AI}
Peiwei Wu and Qian Peng conceived the research program, shaped the
mathematical framework and proof strategy, reviewed and revised the
manuscript, and take responsibility for the content of the paper. AI
tools (Antigravity and Codex) assisted with proof exploration,
verification scripting, and manuscript preparation.

\end{document}